\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,mathtools,booktabs,xcolor}
\definecolor{NAVY}{HTML}{173E66}
\definecolor{linkblue}{HTML}{185A86}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\section}{\scshape}{\color{NAVY}\bfseries}{}{}
\renewcommand{\@settitle}{\begin{center}\fontsize{16.5}{20}\selectfont\bfseries\@title\par\end{center}}
\makeatother
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Hk}{\mathcal H}
\newcommand{\Pp}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\st}{\mu}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ent}{\mathcal E}
\newcommand{\cost}{\mathcal D}
\newcommand{\Q}{\mathcal Q}

\newcommand{\Cinf}{C_c^\infty}
\newcommand{\eps}{\varepsilon}
\newcommand{\A}{\mathcal A}
\newcommand{\avg}{\mathcal W}
\newcommand{\R}{\mathcal R}
\newcommand{\U}{\mathcal U}
\newcommand{\I}{\mathcal I}
\newcommand{\mup}{\mu_p}

\DeclareMathOperator{\supp}{supp}
\title[Signs of Hecke eigenvalues]{\color{NAVY}The least negative Hecke eigenvalue\\ and prescribed signs at small primes}
\author[Z. Dong]{Zikang Dong}
\address{School of Mathematical Sciences, Soochow University, Suzhou, China}
\email{zikangdong@gmail.com}
\date{}
\hypersetup{bookmarksdepth=2,pdfauthor={Zikang Dong},
  pdftitle={The least negative Hecke eigenvalue and prescribed signs at small primes}}
\begin{document}
\begin{abstract}
Let $X=kN$ and give equal weight to the normalized holomorphic newforms of even weight $k$, level $N$ and trivial character. For all sufficiently large $X$, a proportion at least $0.3642^{\pi(y)}$ have $\lambda_f(n)\ge0$ for every $n\le y=2.6325361\log X$, including integers with $(n,N)>1$.
At any set $\Q$ of primes $p\le y$ with $p^2\nmid N$, we prescribe the strict signs $\sigma_p^j$ at $p^j$ for $1\le j\le l_p$, where $\sigma_p=\pm1$ and $p^{l_p}\le y$.
For each sufficiently small fixed $\eps>0$ the proportion is at least $(1/2-\eps)^{\pi(y)}$ when $y\to\infty$ and $y\le\pi^2\log X/(2(\log(1/\eps)-1.5636))$.
For $y\to\infty$ with $y=o(\log X)$ we evaluate the logarithm of the proportion up to $o(1)$ per prescribed prime.
For $y\to\infty$ with $y\le 2\log X/(25\log\log X)$, we obtain the product of the local probabilities with relative error $O(1/\log y)$.
For fixed $A>0$, the same estimate holds up to $A\log X$ if $|\Q|(\log y)^2\le0.08\log X$, with an implied constant depending only on $A$.
At level one we separate the contributions of all prime powers.
The proof combines a trace estimate at arbitrary level with polynomial bounds for $r$ simultaneous signs at large unramified primes. As $r\to\infty$, the bounds have total degree at most $49.87r\log r$ and their integrals under the product measure differ by $O(2^{-r}/\log r)$.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and statements}\label{sec:intro}
Let $\Hk=H_k^*(N)$ be the Hecke-normalized newforms of even weight $k\ge2$, level $N\ge1$ and trivial nebentypus. Write
\[
 f(z)=\sum_{n\ge1}\lambda_f(n)n^{(k-1)/2}e^{2\pi inz},
 \qquad \lambda_f(1)=1,\qquad X=kN.
\]
Unless a weight is specified, each form in $\Hk$ has equal mass. We take $X$ sufficiently large so that $\Hk$ is nonempty, as also follows from Section~\ref{sec:natural}. All logarithms are natural. With the convention $\min\varnothing=+\infty$, put
\[
 n_f=\min\{n\ge1:\lambda_f(n)<0\},\qquad
 n_f^{(N)}=\min\{n\ge1:(n,N)=1,\ \lambda_f(n)<0\}.
\]
Lamzouri \cite[Theorems 1.1 and 1.2]{L} proves an omega result of order
$\log X/\log\log X$ for $n_f^{(N)}$ at squarefree level, including $N=1$.
His lower bound for the proportion is
\[
 \gg\exp\left\{-3\,\frac{\log X\,\log\log\log X}{(\log\log X)^2}\right\}.
\]
Here and below the comparison is with the second arXiv version of \cite{L}. The following theorem increases the length by a factor of order $\log\log X$ and allows an arbitrary level.

\begin{theorem}\label{th:main}
For every sufficiently large $X$, with $y=2.6325361\log X$, one has
\[
 \Pp(n_f>y)\ \ge\ 0.3642^{\pi(y)}.
\]
\end{theorem}

The same lower bound holds for the proportion of forms with $\lambda_f(n)>0$ for every $n\le y$ coprime to $\prod_{p^2\mid N}p$. In particular, at level one,
\[
 \max_{f\in H_k^*(1)} n_f>2.6325361\log k.
\]

The lower bound is $X^{-o(1)}$. At level one we also determine the leading term of the logarithm of the proportion at the cutoff used in the proof of Lamzouri's Theorem~1.1.

Here is a common formulation of the counting results. Let $J=\pi(y)$, take any set $\Q$ of primes $p\le y$ with $p^2\nmid N$, and choose signs $\sigma_p\in\{-1,1\}$ and integers
\[
 1\le l_p\le\lfloor\log y/\log p\rfloor\qquad(p\in\Q).
\]
Write $\A_>$ and $\A_\ge$ for the events
\[
 \sigma_p^j\lambda_f(p^j)>0\quad\text{or, respectively,}\quad
 \sigma_p^j\lambda_f(p^j)\ge0
 \qquad(p\in\Q,\ 1\le j\le l_p).
\]
Statements using $\A$ hold for either convention. With all the admissible primes, all positive signs and maximal $l_p$, the event $\A_\ge$ is exactly $n_f>y$. Indeed $\lambda_f$ is multiplicative, and $p^2\mid N$ forces $\lambda_f(p^j)=0$ for $j\ge1$. Restricting to $p\nmid N$ gives $n_f^{(N)}>y$.

Define the probability measures on $[-1,1]$
\[
 \dd\st(x)=\frac2\pi\sqrt{1-x^2}\dd x,\qquad
 \dd\mup(x)=\frac{1+p^{-1}}{(1+p^{-1})^2-4x^2/p}\dd\st(x).
\]
With $\U=\{p\in\Q:p\nmid N\}$, $\R=\Q\setminus\U$ and $b_p=\cos(\pi/(l_p+1))$, put
\[
 \mathfrak P=2^{-|\R|}\prod_{p\in\U}\mup([b_p,1]).
\]
For $p\in\U$ write $x_p=\sigma_p\lambda_f(p)/2$. Deligne's bound and the Hecke relations give $|x_p|\le1$ and
$\sigma_p^j\lambda_f(p^j)=U_j(x_p)$, where
\[
 U_j(\cos\theta)=\frac{\sin((j+1)\theta)}{\sin\theta}
\]
is defined at the endpoints by continuity. Thus all local inequalities are equivalent to $x_p>b_p$ or $x_p\ge b_p$, respectively. Indeed if $0<\theta\le\pi/2$ and $(l_p+1)\theta>\pi$, the first multiple strictly above $\pi$ is below $2\pi$. Equality at the endpoint gives zero, and $\theta>\pi/2$ already violates the first inequality. For $p\in\R$ the variable $s_p=\sqrt p\,\lambda_f(p)$ is a sign and $\lambda_f(p^j)=\lambda_f(p)^j$.

\begin{theorem}\label{th:sign}
The following estimates are uniform in $\Q$, the signs and the exponents.
\begin{enumerate}
\item For $y=2.6325361\log X$ and all sufficiently large $X$, one has $\Pp(\A_>)\ge 0.3642^J$.
\item Given $0<\eps<1/2$, there is $c_\eps>0$ such that for $y\to\infty$ and $y\le c_\eps\log X$ one has
\[
 \Pp(\A_>)\ge(1/2-\eps)^J.
\]
For all sufficiently small fixed $\eps>0$ one may take
\[
 c_\eps=\frac{\pi^2}{2\big(\log(1/\eps)-1.5636\big)}.
\]
\item If $y\to\infty$, $y=o(\log X)$ and $\Q\ne\varnothing$, then
\[
 \log\Pp(\A)=\log\mathfrak P+o(|\Q|).
\]
In particular, for every $\Q$ one has
\[
 \log\Pp(\A)=-|\Q|\log2+o(J).
\]
\end{enumerate}
\end{theorem}

For $\Q=\varnothing$ both probabilities are one. To deduce the last assertion of part~3, we estimate the contribution of prime powers to $\mathfrak P$. Since $2/3\le\dd\mup/\dd\st\le6$, we have
\[
 \mup([b_p,1])\ge\frac4{3\pi}\int_0^{\pi/(l_p+1)}\sin^2\theta\dd\theta
 \ge\frac{16}{9(l_p+1)^3}.
\]
For $l_p=1$ the probability is $1/2$ by symmetry. For $l_p=2$ it is
\[
 \mup([1/2,1])=\frac2\pi\int_0^{\pi/3}\sin^2\theta\dd\theta+O(1/p)
 =\frac13-\frac{\sqrt3}{4\pi}+O(1/p).
\]
Write $J_2=\#\{p\in\U:l_p\ge2\}$ and
$\kappa_2=-\log(2/3-\sqrt3/(2\pi))$. Then
\begin{equation}\label{eq:localmain}
 \log\mathfrak P=-|\Q|\log2-\kappa_2 J_2+O\big(\pi(y^{1/3})\big).
\end{equation}
Indeed, for $l_p=2$ the logarithmic errors sum to $O(\sum_{p\le\sqrt y}1/p)=O(\log\log y)$. If $l_p=3$, then $p\le y^{1/3}$ and the correction is bounded. For $l_p\ge4$ the lower bound above gives a total error of $O(\pi(y^{1/4})\log\log y)$. Finally $J_2\le\pi(\sqrt y)=o(J)$.

For squarefree $N$, Kowalski, Lau, Soundararajan and Wu \cite[Theorem 3]{K} obtain the lower bound in part~2 at $y=c_\eps\sqrt{\log X\log\log X}$ for prescribed signs at $p\nmid N$, counting zero as either sign. Taking $l_p=1$ at all unramified primes, part~2 reaches the logarithmic range they suggest after their theorem and requires strict signs.

In particular, $c_\eps\log(1/\eps)\to\pi^2/2$ for the choice in part~2. Proposition~\ref{prop:sharp} shows that this leading constant is optimal for the entropy and degree constraints of Section~\ref{sec:boundary}. We do not claim that the additive correction $1.5636$ is optimal.

For comparison at the precise cutoff in the proof of \cite[Theorem 1.1]{L}, specialize part 3 to $N=1$ and $y=(\log k)/(4\log\log k)$. The prime number theorem gives
\[
 \Pp(n_f>y)=
 \exp\left\{-\left(\frac{\log 2}{4}+o(1)\right)
                 \frac{\log k}{(\log\log k)^2}\right\}.
\]
Thus the factor $\log\log\log k$ in the exponent of the lower bound disappears at that cutoff. To obtain a relative asymptotic we distinguish the large unramified primes from the primes dividing the level. Write
\[
 r=\#\{p\in\U:p>\sqrt y\},\qquad d_{\R}=\prod_{p\in\R}p.
\]

\begin{theorem}\label{th:relative}
Fix $A>0$. Let $y\to\infty$ with $y\le A\log X$. If
\begin{equation}\label{eq:relativebudget}
 49.87r\log(2+r)\log y+\log d_{\R}\le3.99\log X,
\end{equation}
then, uniformly in $\Q$, the signs and the exponents,
\[
 \Pp(\A)=\mathfrak P\left(1+O_A(1/\log y)\right).
\]
In particular, the estimate holds if either $|\Q|(\log y)^2\le0.08\log X$ or $r\le y^{2/3}$. For
\[
 y\le\frac{2\log X}{25\log\log X}
\]
it holds for every $\Q$ with an absolute implied constant.
\end{theorem}

Indeed, $r+2\le\pi(y)+2\le y$ for large $y$, so
\[
 49.87r\log(2+r)\log y+\log d_{\R}
 \le49.87(r+|\R|)(\log y)^2\le49.87|\Q|(\log y)^2.
\]
The first sufficient condition follows since $49.87\cdot0.08=3.9896<3.99$.
Under the second, $r\log(2+r)\log y=o(\log X)$ and $d_{\R}\mid N$.
For the assertion about all sets $\Q$, take $A=1$. By the prime number theorem,
\[
 49.87\pi(y)(\log y)^2=(49.87+o(1))y\log y
 \le(3.9896+o(1))\log X<3.99\log X.
\]
At level one the cutoff $\log k/(4\log\log k)$ for all primes lies beyond this range. Theorem~\ref{th:sign}(3) still gives the logarithmic estimate there.

\smallskip\noindent\textbf{Prime powers at level one.}
Suppose $N=1$ and $y\to\infty$ with $y\le2\log k/(25\log\log k)$. If $l_p=1$ for all $p\le y$, each prescribed sign pattern has proportion $2^{-J}(1+O(1/\log y))$. The event $n_f>y$ requires all prime powers up to $y$. Its local product is
\[
 \mathfrak P_{\rm all}(y)=2^{-\pi(y)+\pi(\sqrt y)}
 \prod_{p\le\sqrt y}
 \mup\left(\left[\cos\frac{\pi}{1+\lfloor\log y/\log p\rfloor},1\right]\right).
\]
Here $J_2=\pi(\sqrt y)$. By Theorem~\ref{th:relative} and \eqref{eq:localmain},
\[
 \log\Pp(n_f>y)=-\pi(y)\log2-\kappa_2\pi(\sqrt y)+O\big(\pi(y^{1/3})\big).
\]
In particular $\mathfrak P_{\rm all}(y)/2^{-\pi(y)}\to0$. We can retain the terms from all the prime powers and also evaluate the effect of replacing $\st$ by $\mup$. For $j\ge1$ put
\[
 \theta_j=\frac{\pi}{j+1},\quad I_j=[\cos\theta_j,1],\quad
 A_j=\st(I_j)=\frac{\theta_j-\frac12\sin(2\theta_j)}{\pi},\quad
 \beta_j=\frac{4}{A_j}\int_{I_j}(1-x^2)\dd\st(x).
\]
For $j\ge2$ set $\kappa_j=\log(A_{j-1}/A_j)$, in agreement with the definition of $\kappa_2$ above. With $\gamma_{\rm E}$ denoting Euler's constant, define
\[
 C_{\st}=3\gamma_{\rm E}-\log\zeta(2)
       -\sum_{j\ge1}\beta_j\log(1+1/j).
\]
This series converges absolutely since $\beta_j\le4\pi^2/(j+1)^2$.

\begin{corollary}\label{cor:powers}
Let $N=1$ and $y\to\infty$ with $y\le2\log k/(25\log\log k)$. Then
\[
 \log\Pp(n_f>y)
 =-\pi(y)\log2-\sum_{j=2}^{\lfloor\log y/\log2\rfloor}
        \kappa_j\pi(y^{1/j})+3\log\log y+C_{\st}+O(1/\log y).
\]
For the local product $\mathfrak P_{\rm all}(y)$ in place of $\Pp(n_f>y)$, the same expansion holds as $y\to\infty$ with remainder $O((\log y)^{-2})$ and no restriction involving $k$.
\end{corollary}

If distinct forms at level one are modelled as independent samples from the local laws, the predicted threshold for the maximum is given by
\[
 |H_k^*(1)|\,\mathfrak P_{\rm all}(y)\asymp1.
\]
Since $\log\mathfrak P_{\rm all}(y)\sim-\pi(y)\log2$, this gives the
order of magnitude $\log k\log\log k$ predicted by Lamzouri
\cite[Introduction]{L}. The predicted threshold lies beyond the range
of Theorem~\ref{th:relative}.

\smallskip\noindent\textbf{A single prescribed prime.}
Take $k=2$, $N=\prod_{3\le p\le t}p$ and $y=\log X/(4\log\log X)$. Since $\log X\sim t$, we have $y<t$ for large $t$. The event $n_f^{(N)}>y$ then involves only the powers of $2$. With $l_2=\lfloor\log y/\log2\rfloor$, Theorem~\ref{th:relative} with $\Q=\{2\}$ gives
\[
 \Pp(n_f^{(N)}>y)=\frac{4\pi^2}{(l_2+1)^3}\big(1+O(1/\log y)\big),
\]
since $(\dd\mu_2/\dd\st)(\cos\theta)=6+O(\theta^2)$ as $\theta\to0$. The logarithm is $-3\log\log y+O(1)$, even though $|\Q|=1$.

\smallskip\noindent\textbf{Comparison with joint distribution results.}
For a fixed set of $r$ primes, including primes dividing a squarefree level,
Voros \cite[Lemma 3.1]{V} proves the asymptotic $2^{-r}(1+o(1))$ for
prescribed strict signs. In the proof of his mean-value theorem,
Voros \cite[Section 3.2, (14)]{V} also uses a relative product asymptotic
for sets of unramified primes growing sufficiently slowly.

At level one, Lau and Wang \cite[Theorem 2]{LW} give an absolute error
$O(s\log(p_1\cdots p_s)/\log k)$ for closed boxes when
$s\log(p_1\cdots p_s)\le\delta\log k$ with $\delta$ small.
Their estimate also applies to the strict inequalities above.
Indeed, fix $k$ and the primes, reflect the coordinates with negative prescribed signs and increase closed intervals $[b_p+h,1]$ to $(b_p,1]$ as $h\downarrow0$.
The error is uniform in the endpoints, and both the empirical and the product measures are continuous from below. This argument permits eigenvalues exactly at the excluded endpoints.
For example, take all primes up to
$y=c\log\log k\log\log\log k$ with $0<c<1/\log2$.
Then $s=\pi(y)\sim c\log\log k$, and \eqref{eq:localmain} gives
\[
 \mathfrak P=(\log k)^{-c\log2+o(1)},\qquad
 \frac{s\log(p_1\cdots p_s)}{\mathfrak P\log k}
       =(\log k)^{-1+c\log2+o(1)}.
\]
Thus their absolute error already gives a relative asymptotic in this
shorter range. Theorem~\ref{th:relative} gives an explicit relative error
up to $2\log X/(25\log\log X)$ for the prime-power conditions above
and also permits prescribed signs at primes exactly dividing $N$.

\smallskip
\noindent\textbf{Outline.}
Section~\ref{sec:trace} proves a mixed trace estimate, including the signs at $p\parallel N$. We bound the harmonic mass of the CM forms separately before passing to natural averages. The trace permits total degree of order $J$ when $y\asymp\log X$. In Section~\ref{sec:proj} we truncate an $L^2$ expansion just above its mean degree and estimate the entropy cost of smoothing a jump. Section~\ref{sec:trial} gives an explicit trial function through a conformal change of variables. In Section~\ref{sec:rel} we construct nested one-variable majorants and use inclusion-exclusion at successive degrees. At each step the truncation order depends on the terms already selected. This proves Theorem~\ref{th:relative} and completes Theorem~\ref{th:sign} for sparse sets. We finish by expanding the local product in Corollary~\ref{cor:powers}.

\section{A trace estimate with signs at primes dividing the level}\label{sec:trace}
We give details of the trace range, since it affects the numerical constant. Put
$N_1=\prod_{p\parallel N}p$ and $s_d=\sqrt d\,\lambda_f(d)$ for $d\mid N_1$, with $s_1=1$. Let $\psi(M)=M\prod_{p\mid M}(1+1/p)$.

\begin{proposition}\label{prop:trace}
Fix $0<\delta<1$. There exists $\eta=\eta(\delta)>0$ such that, uniformly for $d\mid N_1$, $(m,N)=1$ and $md\le X^{4-\delta}$,
\begin{equation}\label{eq:trace}
 \EE_{\Hk}\big[s_d\lambda_f(m)\big]=
 \frac{\ind_{d=1}\ind_{m=\square}}{\sqrt m}+O_\delta(X^{-\eta}).
\end{equation}
\end{proposition}

For weight two and prime level, Sarnak and Zubrilina
\cite[Theorem 1]{SZ} obtain the case $d=1$ with error
$O_\eps(m^{1/8}N^{-1/2}(mN)^\eps)$ by taking their second index equal
to one. This gives a power saving throughout the range
$m\le X^{4-\delta}$ in that family. Their Theorem~2 gives a relative
asymptotic for polynomial second moments under a bound on the product
of the prime powers. They also discuss varying weight and composite
level under coprimality assumptions in \cite[Section 6]{SZ}.

For fixed $m$ coprime to $N$, Ross, van Lidth, Wolf and Xue
\cite[Proposition 2.3]{RVWX} estimate the trace of the normalized Hecke
operator composed with an Atkin--Lehner involution on the newspace.
For $d\mid N_1$ the eigenvalue of $W_d$ is $(-1)^{\omega(d)}s_d$,
where $\omega(d)$ counts distinct prime divisors. Thus the main term in
\eqref{eq:trace} agrees with theirs. Kumar, Mondal, Ross and Xue
\cite{KMRX} give effective equidistribution results on Atkin--Lehner
subspaces for one unramified prime at a time.

Here $m$ and $d$ may grow simultaneously, subject to a bound on $md$.
We first remove the oldforms with the sign $s_d$ present. We then
separate the CM forms before passing to the natural average.

\subsection{The harmonic sum}
Use the full Petersson kernel $\Delta_{k,M}$ of \cite[(3-2)]{P} and the harmonic sum
\[
 \avg[\alpha]=\sum_{f\in\Hk} w_f\alpha_f,\quad
 w_f=\frac{\Gamma(k-1)}{(4\pi)^{k-1}\langle f,f\rangle_N}
 \prod_{p\mid N}\frac{1-p^{-1}}{1-|\lambda_f(p)|^2/p}.
\]
These are the positive weights of \cite[Section 3]{P}. Put $B(M)=\prod_{p^2\mid M}(1-p^{-2})$. We use
\begin{equation}\label{eq:old}
 \avg[\lambda_f(m)\lambda_f(d)]
 =\frac1{\psi(N)}\sum_{LM=N}
 \frac{\mu_{\rm Mob}(L)M B(M)}{\psi((d,L))}
 \sum_{\substack{\ell\mid L^\infty\\(\ell,M)=1}}
 \frac{\Delta_{k,M}(m\ell^2,d)}{\ell}.
\end{equation}
Here $\mu_{\rm Mob}$ is the M\"obius function. For $d=1$ this is Petrow's formula \cite[(3-7)]{P}. For squarefree $N$ the extra denominator is the one in \cite[(2.55)]{ILS}. We verify the combination for general level.

Fix a newform $g$ of exact level $R\mid M$ and consider its translates at level $M$. In the normalization of the Petersson kernel the Fourier coefficient of $u^{k/2}g(uz)$ at $n$ is
$\ind_{u\mid n}\sqrt u\,\lambda_g(n/u)$. The orthogonal basis of \cite[Proposition 7.1]{P} uses linear combinations of these translates with multiplicative coefficients $\xi_v(u)$, $u\mid v\mid M/R$. Their common squared norm is
$\langle g,g\rangle_M=\psi(M)\langle g,g\rangle_R/\psi(R)$.
Consequently the contribution factors prime by prime after removing
\[
 \frac{\Gamma(k-1)\psi(R)\lambda_g(m)}
 {(4\pi)^{k-1}\psi(N)\langle g,g\rangle_R}.
\]
For $p\mid N$ put $a=v_p(N)$, $t=v_p(M)$, $b=v_p(R)$, $z=\lambda_g(p)$ and $D_p=1-pz^2/(p+1)^2$. Only $t=a,a-1$ occur, with opposite signs, and $t\ge b$.

First let $p\nmid d$. For $t\ge1$ the local summand before the M\"obius sign is
\[
 \frac{p^t(1-p^{-2})^{\ind_{t\ge2}}}{\psi(p^t)}G(t,b),\qquad
 G(t,b)=\sum_{h=0}^{t-b}|\xi_{p^h}(1)|^2.
\]
In the formulas preceding \cite[Proposition 7.1]{P} the character for $g$ is the principal character modulo its exact level $R$. In particular, for $h\ge2$ the coefficient $\xi_{p^h}(p^{h-2})$ is $\ind_{p\nmid R}\xi_{p^h}(p^h)/p$. These formulas give
\[
 G(t,b)=
 \begin{cases}
 1 & t=b,\\
 (1-z^2/p)^{-1} & t>b\ge1,\\
 D_p^{-1}(1-p^{-2})^{-\ind_{t\ge2}} & t>b=0 .
 \end{cases}
\]
In the last case the terms with $h=1,2$ are $D_p^{-1}-1$ and
$p^{-2}D_p^{-1}/(1-p^{-2})$, when present. For $t=0$ we have $a=1$, $b=0$ and the local series equals
\[
 \sum_{j\ge0}\lambda_g(p^{2j})p^{-j}
 =\frac p{p+1}D_p^{-1}.
\]
Using $z^2=1/p$ if $b=1$ and $z=0$ if $b\ge2$ \cite[Lemma 2.2]{P}, the unsigned summand is independent of $t$ for $t\ge b$. Its values for $b=0,1,\ge2$ are respectively $pD_p^{-1}/(p+1)$, $p/(p+1)$ and $1-1/p$.

For $p\mid d$, one has $a=1$. If $b=0$, the $t=1$ oldspace factor changes from $D_p^{-1}$ to
\[
 z D_p^{-1}+\sqrt p\,\xi_p(1)\xi_p(p)
   =\frac{z}{p+1}D_p^{-1}.
\]
For $t=0$ the same multiplier $z/(p+1)$ comes from the second argument of the kernel and $\psi((d,L))^{-1}$. In particular the local product in the kernel is $\lambda_g(p^{2j})\lambda_g(p)$. If $b=1$ the only term has the extra factor $z$. This proves cancellation unless $R=N$, in which case the factors give exactly the weight and $\lambda_g(d)$ on the left of \eqref{eq:old}. The series can be evaluated on the spectral side by absolute convergence, using the divisor bound at the finitely many primes of $\ell$.

\subsection{The Bessel sum}
For a summand of \eqref{eq:old} let $d_0=(d,L)$, $d_1=(d,M)$, so $d=d_0d_1$. Write $u=m\ell^2$. For $M\mid c$ one has
\[
 |S(u,d;c)|\le \tau(c)c^{1/2}(d_0/d_1)^{1/2}.
\]
Indeed, at $p\mid d_1$ we have $p\nmid u$. The local sum has modulus one when $p\parallel c$ and vanishes when $p^h\parallel c$, $h\ge2$, by translation by $p^{h-1}$ in the local unit sum. Apply the Weil bound at the remaining primes. In particular
$\sqrt d\,(d_0/d_1)^{1/2}/\psi(d_0)\le1$.

We record the elementary estimate, with $\nu=k-1$, $T=4\pi\sqrt{ud}/\nu$ and $0<\eps<1/8$,
\begin{equation}\label{eq:bessel}
 \sum_{M\mid c}c^{-1/2+\eps}|J_\nu(\nu T/c)|
 \ll_\eps (1+T)^\eps
 \left(\frac{\sqrt{T/\nu}}M+\frac1{\nu^{1/3}\sqrt M}\right).
\end{equation}
For $c<T/2$ use $J_\nu(\nu T/c)\ll(\nu T/c)^{-1/2}$. For $c>3T$ the bound $J_\nu(\nu T/c)\ll 2^{-k}\nu T/c$ gives
\[
 \sum_{\substack{M\mid c\\c>3T}}c^{-1/2+\eps}|J_\nu(\nu T/c)|
 \ll_\eps \frac{2^{-k}\nu T}{M}\max(M,3T)^{-1/2+\eps}
 \ll_\eps (1+T)^\eps\frac{\sqrt{T/\nu}}M .
\]
Here the first available multiple is at least $\max(M,3T)$ and $2^{-k}\nu^{3/2}\ll1$. In the middle range the uniform bound of \cite[p.~70]{ILS} gives
\[
 J_\nu(\nu T/c)\ll\nu^{-1/2}
 \left(|c-T|/T+\nu^{-2/3}\right)^{-1/4}.
\]
The nearest multiple of $M$ costs the second term of \eqref{eq:bessel}. The others, ordered by distance, have distances $\gg jM$ for $j\ge1$. Summing $(T/(jM))^{1/4}$ over $j\le 6T/M$ gives $O(T/M)$, as required.

The diagonal $u=d$ requires $m=\ell=d=1$ since $d$ is squarefree and $(m,N)=1$. Hence Petersson's formula, \eqref{eq:old} and \eqref{eq:bessel} yield
\begin{equation}\label{eq:harm}
 \avg[s_d\lambda_f(m)]=C_N\ind_{m=d=1}
 +O_\eps\left((mdX)^\eps
 \left\{\frac{(md)^{1/4}}{X}+\frac1{k^{1/3}\sqrt N}\right\}\right).
\end{equation}
Here $C_N=\psi(N)^{-1}\sum_{LM=N}\mu_{\rm Mob}(L)MB(M)$. One may start with a smaller $\eps$, since
$\prod_{p\mid N}(1-p^{-1/2+2\eps})^{-1}\ll_\eps N^\eps$ for $\eps<1/8$ after adjusting the implied constant, and $\tau(N)=N^{o(1)}$.
The factors of $C_N$ at $p^a\parallel N$ for $a=1,2,\ge3$ are
$(p-1)/(p+1)$, $(p^2-p-1)/(p^2+p)$ and $(1-1/p)^2$. In particular $C_N\gg_\eps N^{-\eps}$ and $C_N\le1$.

\subsection{Harmonic weights and the adjoint value}\label{sec:adj}
Let $\pi_f$ denote the unitary representation attached to $f$ and
$\Pi_f=\operatorname{Ad}(\pi_f)$ its adjoint lift. A superscript $(N)$
on an $L$-function omits the factors at primes dividing $N$. Put
$L_f(s)=L^{(N)}(s,\Pi_f)$. For $\Re s>1$ we have
\begin{equation}\label{eq:adjseries}
 L_f(s)=\sum_{n\ge1}\frac{b_f(n)}{n^s}
 =\zeta^{(N)}(2s)\sum_{(v,N)=1}\frac{\lambda_f(v^2)}{v^s},
 \qquad |b_f(n)|\le\tau_3(n).
\end{equation}
Indeed, at $p\nmid N$ the three adjoint parameters are
$\alpha_p^2,1,\alpha_p^{-2}$ with $|\alpha_p|=1$. Here $\tau_3$ is the
ternary divisor function. The Rankin--Selberg norm formula
\cite[Lemma 2.1]{P} gives the exact identity
\begin{equation}\label{eq:rs}
 w_f L_f(1)=\frac{12\zeta^{(N)}(2)}{(k-1)\psi(N)}.
\end{equation}
For each $p\mid N$ the local factor in the Dirichlet series of that lemma
at $s=1$ is $(1-p^{-1})/(1-|\lambda_f(p)|^2/p)$.
The product of these factors is already in $w_f$. The remaining constants follow from
$\operatorname{vol}(\Gamma_0(N)\backslash\mathbb H)=\pi\psi(N)/3$
and $\Gamma(k)=(k-1)\Gamma(k-1)$.

We need the uniform bound
\begin{equation}\label{eq:atone}
 |L_f(1)|\le X^{o(1)}.
\end{equation}
To include CM forms, use
$L^{(N)}(s,\pi_f\times\widetilde\pi_f)=\zeta^{(N)}(s)L_f(s)$.
The residue of the left side at one is $(\varphi(N)/N)L_f(1)$.
The full Rankin--Selberg function has analytic conductor
$\ll C(\pi_f)^4\ll(Nk^2)^4\le X^8$, and its residue is $\ll_\eps X^\eps$
by \cite[(2.9)--(2.10)]{TZ}. Removing the bad factors costs at most
$2^{4\omega(N)}$, since the local inverse roots have modulus at most $p$
at $p\mid N$ \cite[Section 2.2]{TZ}. This proves \eqref{eq:atone}, as
$\omega(N)$ is the number of prime divisors of $N$ and
$2^{\omega(N)}N/\varphi(N)=X^{o(1)}$.

For later use we record that
\begin{equation}\label{eq:single}
 \max_{f\in\Hk}w_f\le X^{-1/3+o(1)}.
\end{equation}
Let $\I$ consist of $p,p^2$ for $p\le X^{1/3}$ with $p\nmid N$. By the prime number theorem and $\omega(N)\ll\log X$, we have $|\I|=X^{1/3+o(1)}$. Consider the matrix
\[
 \big(\avg[\lambda_f(i)\lambda_f(j)]\big)_{i,j\in\I}.
\]
The Hecke relations involve only indices at most $X^{4/3}$, and the index one occurs once for $i=j$ and never otherwise. By \eqref{eq:harm} the matrix is $C_N$ times the identity up to entrywise errors of size $X^{-1/3+o(1)}$. Bounding the error by its maximum absolute row sum gives an operator norm of at most $X^{o(1)}$ for the whole matrix. Each form contributes a positive semidefinite matrix of rank at most one. Hence
\[
 w_f\sum_{i\in\I}|\lambda_f(i)|^2\le X^{o(1)}.
\]
Each prime contributes at least $3/4$ to the sum of squares since $v^2+(v^2-1)^2\ge3/4$. This proves \eqref{eq:single}.

\subsection{Forms with a quadratic self-twist}\label{sec:cm}
Let $\mathcal C$ be the set of forms for which
$\pi_f\simeq\pi_f\otimes\chi$ for some nontrivial character $\chi$.
Comparison of central characters gives $\chi^2=1$. We identify $\chi$
with its primitive Dirichlet character. These are the CM forms in our
family. The remaining forms have cuspidal adjoint lifts by
Gelbart and Jacquet \cite[Theorem 9.3]{GJ}.

\begin{lemma}\label{lem:cm}
Uniformly in $k$ and $N$ as $X\to\infty$,
\[
 \sum_{f\in\mathcal C}w_f\ll X^{-1/4+o(1)}.
\]
\end{lemma}
\begin{proof}
We first record a conductor restriction for any twist of the same level. Write $a(\cdot)$ for the local conductor exponent. Since $\pi_f$ has trivial central character, Booker, Lee and Str\"ombergsson \cite[Lemma 1.4]{BLS} give
\[
 a(\pi_{f,p}\otimes\chi_p)=2a(\chi_p)
 \qquad\text{if }2a(\chi_p)>a(\pi_{f,p}).
\]
The latter inequality is impossible when the twist has level $N$. Thus $D_\chi^2\mid N$, where $D_\chi$ is the conductor of $\chi$. This argument includes $p=2$. There are $O(2^{\omega(N)})=X^{o(1)}$ possible quadratic characters, since the odd part of a fundamental discriminant is squarefree and its $2$-part divides $8$.

Fix one such $\chi$. On the corresponding subfamily
$(1-\chi(n))\lambda_f(n)=0$ for every $(n,N)=1$.
We construct a sum that vanishes on this subfamily and is concentrated
about a nonzero constant under the harmonic measure.
Put $H=\lfloor X^{1/4}\rfloor$, $Y=\lfloor X^{1/2}\rfloor$ and, for
$a\le H$ with $(a,N)=1$, set
\[
 c_a=\sum_{\substack{aj\le H\\(aj,N)=1}}
      \frac{\mu_{\rm Mob}(j)\mu_{\rm Mob}(aj)}{\varphi(aj)},\qquad
 T_f=\frac1Y\sum_{\substack{a\le H,\,b\le Y\\(ab,N)=1}}
             c_a(1-\chi(ab))\lambda_f(ab)^2 .
\]
Then $T_f=0$ on this subfamily and $|c_a|\le X^{o(1)}/a$.
The choice of $c_a$ will cancel the main term in the coefficient of
$\lambda_f(d^2)$ for $1<d\le H$. Indeed, for $d\le H$ with $(d,N)=1$,
\begin{equation}\label{eq:gcd}
 \sum_a c_a(a,d)
 =\sum_{\substack{n\le H\\(n,N)=1}}\frac{\mu_{\rm Mob}(n)}{\varphi(n)}
       \sum_{a\mid n}\mu_{\rm Mob}(n/a)(a,d)
 =\sum_{n\mid d}\mu_{\rm Mob}(n)=\ind_{d=1}.
\end{equation}
Here and below the outer sum over $a$ is restricted as in the definition of
$c_a$. The inner sum is $\varphi(n)\ind_{n\mid d}$, by expanding
$(a,d)=\sum_{r\mid(a,d)}\varphi(r)$.

For $(n,N)=1$ the Hecke relations give
$\lambda_f(n)^2=\sum_{d\mid n}\lambda_f(d^2)$. Hence
\[
 T_f=\sum_{\substack{d\le HY\\(d,N)=1}}t_d\lambda_f(d^2),\qquad
 t_d=\frac1Y\sum_a c_a
          \sum_{\substack{b\le Y,\ (b,N)=1\\d\mid ab}}(1-\chi(ab)).
\]
For fixed $a,d$ put $h=d/(a,d)$ and write $b=hu$. The inner sum is
\[
 \frac{Y\varphi(N)}{hN}
 +O\big(\tau(N)(1+\sqrt{D_\chi}\log(2D_\chi))\big).
\]
Indeed, insert $\sum_{r\mid(u,N)}\mu_{\rm Mob}(r)$ and apply the
P\'olya--Vinogradov inequality to each character sum. Since $\sqrt{D_\chi}\le X^{1/4}$ and $\sum_a|c_a|\le X^{o(1)}$, division by $Y$ and \eqref{eq:gcd} give
\[
 t_d=\frac{\varphi(N)}{N}\ind_{d=1}+O(X^{-1/4+o(1)})
 \qquad(d\le H,\ (d,N)=1).
\]
For all $d\le HY$ coprime to $N$, counting multiples of $h$ directly yields
\[
 |t_d|\le\frac2d\sum_a|c_a|(a,d)\le\frac{X^{o(1)}}d ,
\]
since $\sum_{a\le H}(a,d)/a\le\tau(d)(1+\log H)$.
Consequently $t_1\ge X^{-o(1)}$ and
\[
 \sum_{d>1}|t_d|^2\ll H X^{-1/2+o(1)}+H^{-1}X^{o(1)}
 \ll X^{-1/4+o(1)} .
\]

In the expansion of $\lambda_f(d^2)\lambda_f(e^2)$ the indices
$(de/g)^2$, $g\mid(d^2,e^2)$, are at most $(HY)^4\le X^3$.
The index $1$ occurs once if $d=e$ and never otherwise. By
\eqref{eq:harm} with the sign variable set to $1$, and since
$\sum_d|t_d|\le X^{o(1)}$, we obtain
\[
 \avg[(T_f-t_1)^2]
 =C_N\sum_{d>1}t_d^2+O(X^{-1/4+o(1)})
 \ll X^{-1/4+o(1)} .
\]
Every form fixed by $\chi$ contributes $w_ft_1^2$ to the left side.
Dividing by $t_1^2$ and summing over $\chi$ proves the lemma.
\end{proof}

\smallskip\noindent
\emph{Why the CM subfamily is separated.}
The large sieve of Duke and Kowalski \cite[Section 2.1 and Corollary 6]{DK}
is formulated for distinct lifts of non-monomial forms. To see the
difficulty with including all forms, consider the estimate in
\cite[Proposition 6.2, (6-4)]{P} with trivial character and coefficients
supported away from $N$. In our notation it would give
\[
 \sum_{f\in\Hk}\left|\sum_{n\le T}a_n b_f(n)\right|^2
 \ll_\eps T^{1+\eps}\sum_{n\le T}|a_n|^2,\qquad T>X^8 .
\]
The following example shows that this bound cannot hold uniformly
over the full family.

Take $k=2$, $N=32p^2$ with $p\equiv3\bmod4$ prime, and put
$\mathcal O=\mathbb Z[i]$. The Hecke character $\Psi$ of infinity
type one sends each odd integral ideal to its unique generator congruent to $1$
modulo $\mathfrak m=(1+i)^3\mathcal O$. Indeed the four units represent
the four invertible classes modulo $\mathfrak m$. The conductor is
exactly $\mathfrak m$, since $-1\equiv1\bmod (1+i)^2$.
For each nontrivial character $\eta$ of
\[
 (\mathcal O/p\mathcal O)^\times/
          \big(\mathbb F_p^\times\langle i\rangle\big)
\]
evaluate $\eta$ on a generator of an ideal prime to $p$. This is
well defined and gives a character of conductor $p\mathcal O$
trivial on rational integers prime to $p$. For odd integers $n$
one has $\Psi((n))=\chi_{-4}(n)n$. Thus the characters $\Psi\eta$
yield CM newforms of level $4\cdot8p^2$ and trivial nebentypus
by the Hecke--Shimura theorem \cite[Theorem 1.4]{Sch}.

The quotient has order $(p+1)/2$. Its $(p-1)/2$ nontrivial characters
give distinct forms. Indeed, for a split prime $q=z\bar z\nmid 2p$
with $z\equiv1\bmod\mathfrak m$, equality of the two Fourier
coefficients gives $(u-v)(z-\bar z/(uv))=0$, where $u=\eta(z)$ and
$v=\eta'(z)$. Since $z$ and $\bar z$ are not associates,
$\bar z/z$ is not a root of unity. Thus $u=v$. At inert primes both
characters are trivial. Unique factorization and the Chinese remainder
theorem now give $\eta=\eta'$.

Set $T=2X^8$ and take $a_n$ to be the indicator of primes
$q\equiv3\bmod4$, $q\ne p$, up to $T$. Their number is
$A\sim T/(2\log T)$. Each of these forms has $\lambda_f(q)=0$, hence
$b_f(q)=\lambda_f(q^2)=-1$. The left side is at least $(p-1)A^2/2$.
Since $X=64p^2$, for every fixed $0<\eps<1/16$ we have
\[
 \frac{(p-1)A^2/2}{T^{1+\eps}A}
 \asymp\frac{p^{1-16\eps}}{\log p}\longrightarrow\infty .
\]
Thus \cite[(6-4)]{P} cannot hold uniformly over the full family. Its use in the
deduction of \cite[Lemma 6.3]{P} leaves a gap in the proof of
\cite[Proposition 3.2]{P}. The example alone does not disprove the
conclusion of that proposition. For Proposition~\ref{prop:trace} we
remove the CM forms by Lemma~\ref{lem:cm} before applying a density
estimate to the cuspidal lifts.

\subsection{A short sum for the adjoint value}\label{sec:zero}
We now approximate the factor in \eqref{eq:rs}. We first count
exceptional \emph{distinct} cuspidal lifts and then bound the number
of forms giving each lift.

\begin{lemma}\label{lem:short}
There exist an absolute constant $\rho>0$ and a subset $\mathcal B\subset\Hk$ with
$\sum_{f\in\mathcal B}w_f\ll X^{-1/4+o(1)}$ such that, for $f\notin\mathcal B$
and integers $2\le Z\le X$,
\[
 L_f(1)=\sum_{n\le Z}\frac{b_f(n)}n+O\big(Z^{-\rho}X^{o(1)}\big).
\]
\end{lemma}
\begin{proof}
For $f\notin\mathcal C$, $\Pi_f$ is a cuspidal representation of
$\mathrm{GL}_3$ with trivial central character. At each place the local
$L$- and $\varepsilon$-factors of $\pi_f\times\widetilde\pi_f$ factor
into those of the trivial representation and of $\Pi_f$
\cite[Section 3.1 and Theorem 9.3]{GJ}. Comparing conductor exponents
in the finite $\varepsilon$-factors (with the standard additive character)
and the gamma factors at infinity, we obtain by \cite[(2.9)]{TZ}
\[
 C(\Pi_f)\ll C(\pi_f\times\widetilde\pi_f)
 \ll C(\pi_f)^4\ll(Nk^2)^4\le X^8.
\]
We may therefore take $Q=X^9$ in the density estimate.

Let $\mathfrak F_3(Q)$ be the family of cuspidal representations of
$\mathrm{GL}_3$ over $\mathbb Q$ in \cite{TZ} with analytic conductor at
most $Q$. As in \cite{TZ}, the unitary central character is required to be
trivial on the diagonally embedded positive reals. This is automatic for
the adjoint lifts above.
For $0\le\sigma\le1$ and $T\ge1$, the zero density theorem of
Thorner and Zaman \cite[Theorem 1.2]{TZ} gives, for some absolute $A_3$,
\[
 \sum_{\Pi\in\mathfrak F_3(Q)}N_\Pi(\sigma,T)
 \ll (QT)^{A_3(1-\sigma)} .
\]
Here $N_\Pi(\sigma,T)$ counts zeros of $L(s,\Pi)$ with real part at
least $\sigma$ and imaginary part of modulus at most $T$. Fix
$0<\rho<1/24$ with $24A_3\rho<1/40$. Taking $T=3X^2$, we find that
at most $O(X^{1/40})$ distinct lifts have a zero in
\[
 \Re s\ge1-2\rho,\qquad |\Im s|\le3X^2 .
\]

By Ramakrishnan \cite[Theorem 4.1.2]{Rama}, two forms with the same adjoint lift differ by a character twist. Equality of the central characters makes this character quadratic or trivial. By the conductor argument in Lemma~\ref{lem:cm}, there are at most $X^{o(1)}$ choices. Thus \eqref{eq:single} bounds the harmonic weight of the exceptional non-CM forms by
\[
 X^{-1/3+1/40+o(1)}=o(X^{-1/4}).
\]
Let $\mathcal B$ consist of these forms together with $\mathcal C$.
Lemma~\ref{lem:cm} gives the asserted bound on its mass.

For $f\notin\mathcal B$ the incomplete function $L_f$ is also zero-free
in the displayed region. At every $p\mid N$ the omitted inverse Euler
factor is a product of at most three factors $1-\alpha p^{-s}$ with
$|\alpha|\le p^{2/5}$ by \cite[(2.4)]{TZ}. Their product over $p\mid N$
is bounded in modulus by $2^{3\omega(N)}$ there. We claim that
\begin{equation}\label{eq:strip}
 |L_f(\sigma+it)|\le X^{o(1)}
 \qquad(1-\rho\le\sigma\le1+\rho,\ |t|\le X^2).
\end{equation}
For fixed $t$ take the branch of $\log L_f$ in the disc of radius
$4\rho$ about $1+2\rho+it$ that agrees with the Euler product at the
centre. Its real part is bounded above by $O_\rho(\log X)$ on this disc.
Indeed, apply \cite[(2.10)]{TZ} to $\Pi_f\times\mathbf1$ on $\Re s=1-2\rho$.
Absolute convergence on $\Re s=1+6\rho$ and the Phragm\'en--Lindel\"of principle give a polynomial bound in $X(3+|\Im s|)$ throughout the strip. Removing the factors at $p\mid N$ costs at most $2^{3\omega(N)}$.
On the disc of radius $\rho$ the logarithm
is $O_\rho(1)$ by absolute convergence. Borel--Carath\'eodory gives
$|\log L_f|\ll_\rho\log X$ on the disc of radius $7\rho/2$.
Hadamard's three-circles theorem, applied to the logarithm, now gives
\[
 \max_{|s-(1+2\rho+it)|\le3\rho}|\log L_f(s)|
 \ll_\rho(\log X)^{\log 3/\log(7/2)}=o(\log X).
\]
This proves \eqref{eq:strip}.

Set $z=Z+1/2$, $u=1/\log X$ and $T_0=X^2$. Truncated Perron inversion
gives
\[
 \sum_{n\le Z}\frac{b_f(n)}{n}
 =\frac1{2\pi i}\int_{u-iT_0}^{u+iT_0}
      L_f(1+s)\frac{z^s}{s}\dd s+O(X^{-2+o(1)}).
\]
Indeed the terms with $z/2<n<2z$ contribute to the error at most
$X^{o(1)}T_0^{-1}\sum_{z/2<n<2z}|n-z|^{-1}$, and the remaining
terms contribute $\ll z^u\zeta(1+u)^3/T_0$ by \eqref{eq:adjseries}.
Shift to $\Re s=-\rho$, crossing only the pole of $1/s$ at zero.
By \eqref{eq:strip}, the horizontal integrals are $O(X^{-2+o(1)})$
and the new vertical integral is $O(Z^{-\rho}X^{o(1)})$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:trace}}\label{sec:natural}
Take $\alpha_f=s_d\lambda_f(m)$ and $Z=\lfloor X^{\delta/4}\rfloor$.
We have $|\alpha_f|\le\tau(m)=X^{o(1)}$ and $\avg[1]\ll1$ by
\eqref{eq:harm}. On $\mathcal B$ both $|L_f(1)|$ and the absolute
sum up to $Z$ are at most $X^{o(1)}$ by \eqref{eq:atone}
and \eqref{eq:adjseries}. Multiplying \eqref{eq:rs} by $\alpha_f$,
summing and applying Lemma~\ref{lem:short} therefore gives
\begin{equation}\label{eq:remove}
 \frac{12\zeta^{(N)}(2)}{(k-1)\psi(N)}\sum_{f\in\Hk}\alpha_f
 =
 \sum_{\substack{a^2v\le Z\\(av,N)=1}}
 \frac{\avg[\alpha_f\lambda_f(v^2)]}{a^2v}
 +O_\delta(X^{-\eta_0}),
\end{equation}
where we may take $\eta_0=\rho\delta/8$, since $\rho\delta/4<1/4$.
In particular the contribution of the exceptional set was estimated
entirely in the harmonic measure.

Expand $\lambda_f(m)\lambda_f(v^2)$ as a sum of
$\lambda_f(mv^2/g^2)$ over $g\mid(m,v^2)$. Including $d$, all indices
are at most $mdZ^2\le X^{4-\delta/2}$. The total error from
\eqref{eq:harm} is $O(X^{-\delta/8+o(1)})$ since the divisor factors
and the sum of $1/(a^2v)$ cost $X^{o(1)}$. The diagonal requires
$d=1$ and $m=v^2$, in which case $g=m$ occurs once.
For $m$ a square with $\sqrt m\le Z$ we have
\[
 \frac1{\sqrt m}\sum_{\substack{a\le(Z/\sqrt m)^{1/2}\\(a,N)=1}}
      \frac1{a^2}
 =\frac{\zeta^{(N)}(2)}{\sqrt m}
    +O(Z^{-1/2}m^{-1/4}).
\]
If $\sqrt m>Z$ the missing term is $O(Z^{-1})$. Hence the main
term in \eqref{eq:remove} is
$C_N\zeta^{(N)}(2)\ind_{d=1}\ind_{m=\square}/\sqrt m$
up to an error $O_\delta(X^{-\eta_0})$.
For $m=d=1$ the main term is $C_N\zeta^{(N)}(2)\ge X^{-o(1)}$.
Dividing by this case proves \eqref{eq:trace} with
$\eta=\rho\delta/16$ and also gives $|\Hk|=X^{1+o(1)}$.\hfill$\square$

\subsection{Transfer to polynomials}\label{sec:transfer}
The $U_j$ are orthonormal for $\st$ and
$\dd\mup/\dd\st=\sum_{i\ge0}p^{-i}U_{2i}$. Thus \eqref{eq:trace} agrees with independent $x_p$ of laws $\mup$ and independent fair signs $s_p$. Let
\[
 V=2^{-|\R|}\prod_{p\in\R}(1+\sigma_ps_p),\qquad \nu_{\U}=\bigotimes_{p\in\U}\mup .
\]
Fix $0<\delta<1$ and take $\eta=\eta(\delta)$ from Proposition~\ref{prop:trace}.
For a polynomial $F$ in the unramified variables, of total degree $D$, suppose
\begin{equation}\label{eq:support}
 D\log y+\sum_{p\in\R}\log p\le(4-\delta)\log X,\qquad
 \binom{D+J}{J}(1+D/J)^J\int |F|\dd\st^{\otimes|\U|}\le X^{\eta/2}.
\end{equation}
Then, uniformly in $F$ and with $\eta'=\eta/2$,
\begin{equation}\label{eq:transfer}
 \EE_{\Hk}[VF]=2^{-|\R|}\int F\dd\nu_{\U}+O_\delta(X^{-\eta'}).
\end{equation}
Indeed the expansion of $V$ has absolute coefficient sum one. The tensor expansion of $F$ has at most $\binom{D+J}{J}$ terms. Each coefficient is bounded by the displayed $L^1$ norm times $(1+D/J)^J$, by $|U_j|\le j+1$ and the arithmetic-geometric mean inequality, padding the multi-index with zeros up to length $J$. Reflection of any coordinate only changes signs in this expansion. Each term has $md\le X^{4-\delta}$, so the errors in \eqref{eq:trace} sum to $O_\delta(X^{-\eta/2})$. In the applications we bound the left side of the second inequality in \eqref{eq:support} by $X^{o(1)}$ uniformly over the polynomials in question, with the auxiliary parameters fixed.

For comparison with \cite[Theorem 2]{SZ}, we record the corresponding
second moment with a separate degree bound at each prime.

\begin{corollary}\label{cor:moment}
Let $0<\delta<1$, and take $\eta$ from Proposition~\ref{prop:trace}.
For nonnegative integers $e_p$ put $B=\prod_{p\in\U}p^{e_p}$.
If $B^2d_{\R}\le X^{4-\delta}$, then, uniformly for complex polynomials
$P$ satisfying $\deg_{x_p}P\le e_p$ for each $p\in\U$,
\[
 \EE_{\Hk}[V|P|^2]
  =2^{-|\R|}\big(1+O_\delta(X^{-\eta/2})\big)
     \int |P|^2\dd\nu_{\U}.
\]
\end{corollary}
\begin{proof}
Omit the variables with $e_p=0$. Expand $P$ in the tensor basis formed
from the $U_j$, with coefficients $c_{\boldsymbol j}$. There are at
most $\tau(B)$ coefficients. Since
$U_iU_j=\sum_{h=0}^{\min(i,j)}U_{i+j-2h}$, each pair of terms in
$P\overline P$ yields at most $\tau(B)$ terms. Every resulting index
satisfies $md\le B^2d_{\R}$. The main terms in \eqref{eq:trace}
give the indicated integral with factor $2^{-|\R|}$.
The absolute coefficient sum of $V$ is one, so by Cauchy--Schwarz
the total error is
\[
 \ll_\delta X^{-\eta}\tau(B)^2\sum_{\boldsymbol j}|c_{\boldsymbol j}|^2
 \ll_\delta X^{-\eta}\tau(B)^2(3/2)^{\omega(B)}\int |P|^2\dd\nu_{\U},
\]
where we used orthogonality for $\st$ and $\dd\mup/\dd\st\ge2/3$.
Since $2^{|\R|}\tau(B)^2(3/2)^{\omega(B)}=X^{o(1)}$, this proves the claim.
\end{proof}

The case $P=1$ gives the mass of the prescribed sign subfamily.
Dividing the formula for general $P$ by this mass gives the corresponding
conditional second moment.
In the next section we instead use \eqref{eq:transfer} to control the
sum of the degrees over all coordinates at once.

\section{Truncation in total degree}\label{sec:proj}
For a real $h\in\Cinf((0,1))$, extended by zero, with $\int h^2\dd\st=1$, write
\[
 a_j=\int hU_j\dd\st,\qquad
 \cost(h)=\sum_{j\ge0}j a_j^2,\qquad
 \ent(h)=\int h^2\log h^2\dd\st,\quad 0\log0=0.
\]
The numbers $a_j$ decrease faster than any power, by the sine expansion of $\sin\theta\,h(\cos\theta)$. Since the positive half has measure $1/2$, Jensen's inequality gives $\ent(h)\ge\log2$.

To keep track of the number of prescribed primes, put
\begin{equation}\label{eq:scale}
 M=\max\{|\Q|,\lceil y^{2/3}\rceil\}.
\end{equation}
For large $y$ we have $M\le J$ and $\pi(\sqrt y)(\log y)^4=o(M)$.
We shall use $M$ for the truncation and concentration estimates, while
$J=\pi(y)$ still occurs in \eqref{eq:support}.

\begin{proposition}\label{prop:entropy}
Fix such an $h$ and $c>0$ with
\begin{equation}\label{eq:budget}
 c\max(2\cost(h),1)<4 .
\end{equation}
For each $\gamma>0$, uniformly for $y\to\infty$, $y\le c\log X$, one has
\[
 \log\Pp(\A_>)\ \ge\
 -r\ent(h)-|\R|\log2-\gamma M ,
 \qquad r=\#\{p\in\U:p>\sqrt y\}.
\]
\end{proposition}

\begin{proof}
Write $\U_0=\{p\in\U:p\le\sqrt y\}$ and $\U_1=\U\setminus\U_0$. Put $q=|\R|$. In view of \eqref{eq:budget}, choose $\xi>0$ so small that
\[
 c\big(\max\{2\cost(h),1\}+3\xi\big)<4.
\]
On the $r$ large coordinates define
\[
 H=\prod_{p\in\U_1}h(x_p),\quad D=\lfloor r\cost(h)+\xi M\rfloor,\quad
 P=\sum_{\sum j_p\le D}\prod_{p\in\U_1}a_{j_p}U_{j_p}(x_p).
\]
Under $\st^{\otimes r}$, orthogonality gives
\begin{equation}\label{eq:prob}
 \|P-H\|_2^2
   =\Pp(Y_1+\cdots+Y_r>D)\ll_{h,\xi,A} M^{-A}
\end{equation}
for every fixed $A>0$, where the independent $Y_i$ have law
$\Pp(Y_i=j)=a_j^2$. Indeed their mean is $\cost(h)$ and they have moments of every order. In the centered $2v$-th moment only tuples with each index repeated at least twice survive, giving $O_v((1+r)^v)$ with a constant depending on $h$. Since the $Y_i$ are integer-valued, the event in \eqref{eq:prob} requires a deviation exceeding $\xi M$. Markov's inequality gives $O_{h,\xi,v}((1+r)^v/M^{2v})=O_{h,\xi,v}(M^{-v})$. Empty products are one, so this argument includes $r=0$.

On these coordinates the density $\dd\nu_{\U_1}/\dd\st^{\otimes r}$ is bounded above and below by positive absolute constants since
$\sum_{\sqrt y<p\le y}1/p=O(1)$. Thus
\begin{equation}\label{eq:modelnorm}
 \int P^2\dd\nu_{\U_1}\asymp1,\qquad
 \int |P^2-H^2|\dd\nu_{\U_1}\ll_A M^{-A}.
\end{equation}
The second estimate follows by Cauchy--Schwarz, increasing $A$ in \eqref{eq:prob}.

\smallskip\noindent
\emph{Small primes and degree.}
Put $T=\lceil(\log y)^4\rceil$ and use the nonnegative weight
\[
 S=\prod_{p\in\U_0}\left(\frac{1+x_p}{2}\right)^T,\qquad
 W=VSP^2.
\]
Each local integral in $S$ is $\gg T^{-3/2}$ by integration on $[1-1/T,1]$, since $\dd\mup/\dd\st\asymp1$ uniformly. Hence
$I_0=\int S\dd\nu_{\U_0}\ge \exp(-o(M))$.
For the polynomials below we multiply $SP^2$ by one further factor of degree $O_h(\log M)$ or by a fixed-degree polynomial of bounded supremum norm. Their total degrees are at most
$2r\cost(h)+2\xi M+o(M)$, since $T\pi(\sqrt y)=o(M)$. Including the $q$ ramified signs, the left side of the first inequality in \eqref{eq:support} is at most
\[
 (2r\cost(h)+q+2\xi M+o(M))\log y
 \le\big(\max\{2\cost(h),1\}+2\xi+o(1)\big)y ,
\]
since $r+q\le M\le J$ and $J\log y\sim y$. The choice of $\xi$ leaves a fixed margin in this inequality. For the second condition in \eqref{eq:support}, the total degree is $O(M)$ and $\int SP^2\dd\st^{\otimes|\U|}\le1$. Even allowing extra factors of supremum norm $M^{O(1)}$, the bound is $\exp(O(J))=X^{o(1)}$. In particular
\begin{equation}\label{eq:mass}
 \EE_{\Hk}W=2^{-q}I_0\int P^2\dd\nu_{\U_1}+O(X^{-\eta'})
 \gg 2^{-q}\exp(-o(M)).
\end{equation}
Write $\Pp_W$ for the probability obtained by weighting $\Hk$ by $W$ and renormalizing. Since $\EE_{\Hk}W\ge\exp(-O(M))=X^{-o(1)}$, the errors in \eqref{eq:transfer} remain negligible after division by this mass and summation over at most $M$ primes.

\smallskip\noindent
\emph{Excluding failures.}
For $p\in\U_0$, if $x_p\le b_p$ its factor in $S$ is at most $\exp(-c_1(\log y)^2)$ since $1-b_p\gg(\log y)^{-2}$. Remove just this factor and apply \eqref{eq:transfer} again. The cost relative to \eqref{eq:mass} is $O(T^{3/2})$ before the exponential saving. The sum of these failure probabilities is $o(1)$.

For $p\in\U_1$ a failure means $x_p\le0$. Choose $\beta>0$ with $\supp h\subset[\beta,1]$ and put $L=\lceil C_h\log M\rceil$ with $(1-\beta)^L\le M^{-4}$. The polynomial $(1-x_p)^L$ is nonnegative and at least one on failure. By \eqref{eq:modelnorm},
\[
 \int (1-x_p)^LP^2\dd\nu_{\U_1}
 \ll M^{-4}+2^L O_A(M^{-A})\ll M^{-4}.
\]
Here $A$ is chosen after $C_h$. Applying \eqref{eq:transfer} one prime at a time and summing proves
$\Pp_W(\A_>)=1-o(1)$. Only one extra factor of degree $L$ occurs in any trace.

\smallskip\noindent
\emph{Size of the projection on most of the weighted mass.}
For $0\le t\le2\pi$ let
\[
 h_t(x)=\sum_{j\ge0}a_j e^{ijt}U_j(x).
\]
The series converges uniformly and $\int|h_t|^2\dd\st=1$. Taking Fourier coefficients of the product gives
\begin{equation}\label{eq:phase}
 |P|\le(D+1)\max_t\prod_{p\in\U_1}|h_t(x_p)|.
\end{equation}
For any fixed continuous real $g$ on $[-1,1]$,
\begin{equation}\label{eq:empirical}
 \frac1M\sum_{p\in\U_1}
 \left(g(x_p)-\int gh^2\dd\st\right)\ \longrightarrow\ 0
 \quad\text{in $\Pp_W$-probability}.
\end{equation}
For polynomial $g$, put $g_0=g-\int gh^2\dd\st$. Apply \eqref{eq:transfer} to $SP^2$ times the square of the average in \eqref{eq:empirical}, and use \eqref{eq:modelnorm} to replace $P^2$ by $H^2$ in the resulting integral. The bounded density comparison on the large coordinates gives
\[
 \int\left|\frac1M\sum_{p\in\U_1}g_0(x_p)\right|^2 H^2\dd\nu_{\U_1}
 \ll\int\left|\frac1M\sum_{p\in\U_1}g_0(x_p)\right|^2 H^2\dd\st^{\otimes r}
 =\frac r{M^2}\int g_0^2 h^2\dd\st .
\]
The equality uses independence and centring under $H^2\dd\st^{\otimes r}$. Dividing by \eqref{eq:mass} cancels the factor $2^{-q}I_0$ and gives a second moment $O_g(1/M)$ under $\Pp_W$. Uniform polynomial approximation proves \eqref{eq:empirical}. Since $r\le M$, the centred average changes by at most $2\|g-\widetilde g\|_\infty$ when $g$ is replaced by $\widetilde g$. A finite net therefore gives uniform convergence in probability over each compact family of continuous functions.

Apply this to $g_t(x)=\log(|h_t(x)|^2+\tau)$ for fixed $\tau>0$. Jensen's inequality with probability $h^2\dd\st$ gives
\[
 \int h^2 g_t\dd\st
 \le\ent(h)+\log\int (|h_t|^2+\tau)\dd\st
 =\ent(h)+\log(1+\tau).
\]
Here Jensen's inequality is applied to $(|h_t|^2+\tau)/h^2$ on $\{h\ne0\}$. The family $\{g_t:0\le t\le2\pi\}$ is compact in the uniform norm by the uniform convergence defining $h_t$. It follows from \eqref{eq:phase} and \eqref{eq:empirical} that
\[
 2\log|P|\le 2\log(D+1)+r\big(\ent(h)+\log(1+\tau)\big)+o_{\Pp_W}(M),
\]
where we read $\log0=-\infty$. Choose $\tau$ so that $\log(1+\tau)<\gamma/4$. Since $\log(D+1)=o(M)$, the set
\[
 B=\A_>\cap\{P^2\le\exp(r\ent(h)+\gamma M/2)\}
\]
has $\Pp_W(B)=1-o(1)$. As $W\le P^2$, we obtain
\[
 \Pp(\A_>)\ge \Pp_W(B)\,\EE_{\Hk}W\,
       \exp(-r\ent(h)-\gamma M/2).
\]
The proposition follows from \eqref{eq:mass}.
\end{proof}

\subsection{Near the independent exponent}\label{sec:boundary}
For $0<\eps<1/2$ put $L=\log(1/\eps)$. To prove part~2 of Theorem~\ref{th:sign} for small fixed $\eps$, we seek a real unit vector $h\in\Cinf((0,1))$ with
\begin{equation}\label{eq:sm}
 \ent(h)-\log2<-\log(1-2\eps),\qquad
 \cost(h)<\frac4{\pi^2}(L-1.5636).
\end{equation}
We approximate $\sqrt2\,\ind_{x>0}$ by averaging over the position of its jump. The constant term in the degree depends on the distribution of this position.

\smallskip\noindent
\emph{The entropy.}
Fix $0<\delta<1/4$. We use the increasing function
\[
 q(u)=\frac{u^2}{1-u^2}+a u^2,\qquad a=\frac{47}{50},\qquad
 q_\delta(u)=q\big(\delta+(1-2\delta)u\big)\quad(0<u<1).
\]
The quadratic term permits an explicit evaluation of the constant
in the degree by a rapidly converging series.
Let $T=q_\delta(U)$ with $U$ uniform on $(0,1)$, write
$F(s)=\Pp(T\le s)$ and let $T'$ be an independent copy of $T$.
Since $q'$ has a positive minimum on $[\delta,1-\delta]$, the density
of $T$ is smooth on its support $[t_0,t_1]\subset(0,\infty)$ and has
bounded variation when extended by zero. For $0<wt_1<\pi/2$ put
\[
 g_w(\cos\theta)=\sqrt2\,F\big((\pi/2-\theta)/w\big)
 \quad(0\le\theta\le\pi),\qquad H_w=g_w/\|g_w\|_{L^2(\st)}.
\]
Using $(2/\pi)\sin^2\theta\dd\theta$ for the measure in the angular variable and substituting $s=(\pi/2-\theta)/w$, we obtain
\begin{align*}
 \|g_w\|_2^2&=1-\frac{4w}\pi\int_0^\infty(1-F(s)^2)\dd s+O_\delta(w^3),\\
 \int g_w^2\log(g_w^2/2)\dd\st
   &=\frac{4w}\pi\int_0^\infty F(s)^2\log F(s)^2\dd s+O_\delta(w^3).
\end{align*}
After normalization this gives
\begin{equation}\label{eq:profile-entropy}
 \ent(H_w)=\log2+\frac{4w}\pi A_\delta+O_\delta(w^2),
\end{equation}
where
\[
 A_\delta=\int_0^\infty (1-F^2+F^2\log F^2)\dd s
          =4\int_0^1 u(-\log u)q_\delta(u)\dd u .
\]
Indeed $1-v^2+v^2\log v^2=4\int_v^1 u(-\log u)\dd u$, and the set of $s\ge0$ with $F(s)\le u$ has length $q_\delta(u)$ for $0<u<1$.

\smallskip\noindent
\emph{The degree.}
Write $\ell=\pi/2-wT$, $B_j=\EE\sin(j\ell)$ and $W_\delta=\EE\log|T-T'|$. As $g_w(\cos\theta)=\sqrt2\,\Pp(\theta\le\ell)$, integration gives, for $j\ge1$,
\[
 \int g_w U_j\dd\st=\frac{\sqrt2}\pi
             \left(\frac{B_j}j-\frac{B_{j+2}}{j+2}\right).
\]
We have $B_j+B_{j+2}=2\EE[\sin((j+1)\ell)\sin(wT)]=O_\delta(1/j)$ uniformly in $w$. In fact, the product of the density of $T$ with $\sin(wt)$ has total variation $O_\delta(w)$, including the endpoint jumps, so we may integrate by parts at frequency $(j+1)w$. It follows that
\[
 R_j(w)=j\left(\frac{B_j}j-\frac{B_{j+2}}{j+2}\right)^2
            -\frac{4B_j^2}j=O_\delta(j^{-2}).
\]
Since $B_j\to\sin(j\pi/2)$ as $w\downarrow0$, dominated convergence yields
\[
 \lim_{w\downarrow0}\sum_{j\ge1} R_j(w)
 =\sum_{\substack{j\ge1\\ j\ {\rm odd}}}
   \left(-\frac3j+\frac3{j+2}-\frac2{(j+2)^2}\right)
 =-1-\frac{\pi^2}4 .
\]
For the other sum, the product formula for sines gives
\begin{align*}
 \sum_{j\ge1}\frac{B_j^2}j
 &=\frac12\EE\log\frac{\cos(w(T+T')/2)}{|\sin(w(T-T')/2)|}\\
 &=\frac12\big(\log(2/w)-W_\delta\big)+O_\delta(w^2).
\end{align*}
To justify the first equality, insert $r^j$ with $1/2<r<1$ and use
$\sum_{j\ge1}r^j\cos(jt)/j=-\log|1-re^{it}|$. For fixed $w$, the identity
$|1-re^{it}|^2=(1-r)^2+4r\sin^2(t/2)$ bounds the resulting integrand in absolute value by $C_{\delta,w}+|\log|T-T'||$. This is integrable by the bounded density and compact support. Let $r\uparrow1$ by monotone convergence on the left and dominated convergence on the right. The Taylor estimates in the second equality are uniform on the support after extracting $|T-T'|$ from the sine.

Dividing the degree of $g_w$ by $\|g_w\|_2^2$ changes it by $O_\delta(w\log(1/w))$. We conclude that, for fixed $\delta$ as $w\downarrow0$,
\begin{equation}\label{eq:profile-degree}
 \cost(H_w)=\frac4{\pi^2}
 \left(\log(1/w)+\log2-W_\delta-\frac12-\frac{\pi^2}8+o_\delta(1)\right).
\end{equation}

\smallskip\noindent
\emph{Evaluation of the constant.}
Since $q_\delta(u)\ll(1-u)^{-1}$ uniformly in $\delta$, dominated
convergence and the geometric series give
\[
 A_0:=\lim_{\delta\downarrow0} A_\delta
   =4\int_0^1 u(-\log u)q(u)\dd u
   =\sum_{n\ge1}\frac1{(n+1)^2}+\frac a4
   =\frac{\pi^2}6-1+\frac a4 .
\]
To evaluate $W_\delta$, use the factorization
\[
 q(u)-q(v)=\frac{u^2-v^2}{(1-u^2)(1-v^2)}
              \big(1+a(1-u^2)(1-v^2)\big).
\]
On $0<v<u<1$, putting $v=ut$ gives
$\log(u^2-v^2)=2\log u+\log(1-t^2)$. Thus the logarithm of the
absolute value of the first factor is integrable over the unit square,
with integral
\[
 -1+\int_0^1\log(1-t^2)\dd t-2\int_0^1\log(1-u^2)\dd u
 =1-2\log2.
\]
The logarithm of the second factor is bounded. As $W_\delta$ is the
average of $\log|q(u)-q(v)|$ over $[\delta,1-\delta]^2$, it follows that
\[
 W_0:=\lim_{\delta\downarrow0}W_\delta
   =1-2\log2+\EE\log(1+aZZ'),
\]
where $Z=1-U^2$ and $Z'$ is an independent copy.

Put $r_0=a/(1+a)=47/97$ and
$M_j=\EE Z^j=\prod_{i=1}^j 2i/(2i+1)$, with $M_0=1$.
The moment formula follows by integration by parts.
Expanding $\log(1-r_0(1-ZZ'))$ gives
\begin{align*}
 \EE\log(1+aZZ')&=\log(1+a)-S_{24}-R_{24},\\
 S_{24}&=\sum_{n=1}^{24}\frac{r_0^n}{n}
            \sum_{j=0}^n(-1)^j\binom nj M_j^2 .
\end{align*}
The inner sum is $\EE(1-ZZ')^n\in[0,1]$, so
\[
 0\le R_{24}\le\frac{r_0^{25}}{25(1-r_0)}<1.055\cdot10^{-9}.
\]
Consequently
\begin{align*}
 B_*&:=\log\frac{\pi}{4A_0}+W_0+\frac12+\frac{\pi^2}8\\
    &=\frac32+\frac{\pi^2}8+\log\frac{\pi(1+a)}{16A_0}
                          -S_{24}-R_{24}.
\end{align*}
Rational summation gives $0.33282901030252<S_{24}<0.33282901030253$.
With $3.14159265358<\pi<3.14159265360$ this yields
\[
 1.56360897<B_*<1.56360898 .
\]
For this computation we bound the numerator and denominator of
$x=\pi(1+a)/(16A_0)$ separately. At each endpoint of the resulting
interval we put $z=(x-1)/(x+1)$ and use
\[
 \left|\log x-2\sum_{i=0}^{35}\frac{z^{2i+1}}{2i+1}\right|
 \le\frac{2|z|^{73}}{73(1-z^2)} .
\]

\smallskip\noindent
\emph{Choice of parameters.}
One can make both margins explicit. Take
$\delta=10^{-8}$, $\lambda=1.785125$, $b=1-2\delta$ and $u_\delta=\delta+bu$.
For $u\le1/2$ we have $q'\le3$ on $[u,u_\delta]$, while $u_\delta\le u$
for $u\ge1/2$. Thus $A_\delta\le A_0+3\delta$. Moreover
\[
 \frac{1-u_\delta^2}{1-u^2}\le1+\frac{\delta}{1-u}.
\]
Indeed, the quotient is at most one for $u\le1/2$, and otherwise
$(1+u_\delta)/(1+u)\le1$. Using $u_\delta+v_\delta\ge b(u+v)$
in the factorization of $q(u)-q(v)$ gives, for $u\ne v$,
\[
 \frac{|q_\delta(u)-q_\delta(v)|}{|q(u)-q(v)|}
 \ge\frac{b^2}{(1+\delta/(1-u))(1+\delta/(1-v))}.
\]
Taking logarithms and integrating over the unit square yields
\[
 W_\delta-W_0\ge 2\log b
       -2\big((1+\delta)\log(1+\delta)-\delta\log\delta\big).
\]
Using the bounds for $A_0,B_*$ and the same logarithm series as above, with $\log\delta=-8(3\log2+\log(5/4))$, we find
\begin{align*}
  \frac{4\lambda A_\delta}{\pi}&<1.999995,\\
  \log\lambda+W_\delta-\log2+\frac12+\frac{\pi^2}8
   &=B_*+\log(2\lambda A_0/\pi)+W_\delta-W_0>1.5636059 .
\end{align*}
Set $w=\lambda\eps$. Since $-\log(1-2\eps)=2\eps+O(\eps^2)$,
\eqref{eq:profile-entropy} and \eqref{eq:profile-degree} give both
strict inequalities in \eqref{eq:sm} for $H_w$ whenever $\eps$ is
sufficiently small.

For each such fixed $\eps$ we now approximate $H_w$ by smooth unit vectors. The function $G(\theta)=\sin\theta\,H_w(\cos\theta)$ vanishes near $\pi/2$ and on $[\pi/2,\pi]$. It is Lipschitz and $G(\theta)=O(\theta)$ at zero. Multiply $H_w(\cos\theta)$ by a smooth cutoff vanishing on $[0,v]$ and equal to one for $\theta\ge2v$, with derivative $O(1/v)$. The corresponding change in $G$ tends to zero in $H^1_0(0,\pi)$. For each fixed $v$, mollify the cut-off angular function with a nonnegative kernel of integral one and sufficiently small support in $(-v/2,v/2)$. We can make the additional error in $H^1$ after multiplication by $\sin\theta$ less than $v$. These uniformly bounded approximants have compact support in $(0,\pi/2)$ for small $v$ and converge pointwise in the interior. The resulting functions of $x$ belong to $\Cinf((0,1))$. Parseval's identity for the derivatives of the sine series gives convergence of the degrees, and bounded convergence gives convergence of the entropies. Normalizing preserves these limits.

Let $h_\eps$ be a smooth unit vector satisfying \eqref{eq:sm}. The choice $c_\eps=\pi^2/(2(L-1.5636))$ satisfies \eqref{eq:budget} for all sufficiently small fixed $\eps$. Choose $\gamma>0$ so that $\ent(h_\eps)+\gamma<-\log(1/2-\eps)$. Since $r+|\R|\le M\le J$ and $\ent(h_\eps)\ge\log2$, Proposition~\ref{prop:entropy} gives the asserted lower bound. For a larger fixed $\eps<1/2$ we may use the result for any sufficiently small fixed $\eps'<\eps$.

\begin{proposition}\label{prop:sharp}
For $0<\eps<1/2$ let $d_\eps$ be the infimum of $\cost(h)$ over the smooth unit vectors of Proposition~\ref{prop:entropy} satisfying $\ent(h)<-\log(1/2-\eps)$. Then
\[
 d_\eps=\frac4{\pi^2}\log(1/\eps)+O(1)\qquad(\eps\downarrow0).
\]
\end{proposition}
\begin{proof}
The upper bound follows from \eqref{eq:sm}. For the converse, take any admissible $h$ and put $V(\theta)=\sin\theta\,h(\cos\theta)$ on the circle. The sine coefficients of $V$ are $a_{n-1}$ for $n\ge1$. Apply Parseval's identity to $V(\theta+t)-V(\theta)$ and use
\[
 \int_{-\pi}^\pi\left|\frac{\sin(nt/2)}{\sin(t/2)}\right|^2\dd t=2\pi n
 \qquad (n\ge1).
\]
It follows that
\begin{align*}
 \cost(h)+1
 &=\frac1{2\pi^2}\int_{-\pi}^\pi\int_{-\pi}^\pi
 \frac{|V(\theta)-V(\phi)|^2}{4\sin^2((\theta-\phi)/2)}\dd\theta\dd\phi\\
 &\ge\frac1\pi\int_0^1\frac{h(x)^2}{x}\dd\st(x).
\end{align*}
Indeed, $V$ vanishes for $\pi/2\le|\theta|\le\pi$. Retain both orders of the pairs lying in opposite half circles and use
$\int_{\pi/2}^{3\pi/2}(4\sin^2((\theta-\phi)/2))^{-1}\dd\phi=1/\cos\theta$ for $|\theta|<\pi/2$.

Write $\dd Q=2\ind_{x>0}\dd\st$ and $f=h^2/2$. Then $\int f\dd Q=1$ and
\[
 \int(\sqrt f-1)^2\dd Q
 \le\int(f\log f-f+1)\dd Q
 =\ent(h)-\log2=O(\eps).
\]
Using $f\ge1-2|\sqrt f-1|$ and Cauchy--Schwarz on $[\eps,1]$ gives
\[
 \int_0^1\frac{h^2}{x}\dd\st
 \ge \int_\eps^1\frac{\dd Q}{x}
       -O\left(\sqrt{\eps\int_\eps^1 x^{-2}\dd Q}\right)
 =\frac4\pi\log(1/\eps)-O(1).
\]
Here $\int_\eps^1 x^{-2}\dd Q\ll1/\eps$ and $\dd Q=(4/\pi)(1+O(x^2))\dd x$ near zero. This proves the lower bound.
\end{proof}

For sufficiently small $\eps$, the supremum of the lengths $c$ allowed by \eqref{eq:budget} under the entropy constraint of Proposition~\ref{prop:sharp} is
\[
 \min\{4,2/d_\eps\}=\frac{\pi^2}{2\log(1/\eps)}
          \left(1+O\left(\frac1{\log(1/\eps)}\right)\right).
\]
This limits the choice of a single function $h$ in Proposition~\ref{prop:entropy}. It gives no upper bound for the range of the sign estimate itself.

\subsection{The logarithmic estimate for large sets of primes}\label{sec:logdense}
Suppose $y=o(\log X)$, $y\to\infty$ and $|\Q|\ge y^{2/3}$, so $M=|\Q|$.
For every sufficiently small fixed $u>0$, take a smooth unit vector $h_u$ satisfying \eqref{eq:sm} with $\eps=u$. Once $u$ is fixed, there is a $c>0$ satisfying \eqref{eq:budget} for $h_u$, and eventually $y\le c\log X$. By Proposition~\ref{prop:entropy},
\[
 \frac{\log\Pp(\A)}{M}\ge-\ent(h_u)-\gamma
                          >\log(1/2-u)-\gamma.
\]
First let $X$ tend to infinity and then let $u,\gamma$ tend to zero.
This gives a lower limit of at least $-\log2$.

For the upper bound, fix $0<\gamma<1/4$ and majorize $\ind_{x\ge0}$ by a nonnegative polynomial with $\st$-integral at most $1/2+\gamma$. This follows by uniformly approximating a continuous majorant and adding the approximation error. At $p>\sqrt y$ the $\mup$-integral is at most $1/2+2\gamma$ for large $y$. Drop the small unramified coordinates and apply \eqref{eq:transfer} to the product of these majorants with the sign factor $V$. The degree is $O_\gamma(M)$, the coefficient bound in \eqref{eq:support} is $\exp(O_\gamma(J))$, and the logarithm of the largest index is $O_\gamma(J\log y)=o(\log X)$. Hence
\[
 \Pp(\A)\le 2^{-q}(1/2+2\gamma)^r+O_\gamma(X^{-\eta'}).
\]
Here $q=|\R|$ and $r+q=M+O(\pi(\sqrt y))=M+o(M)$. The first term is at least $2^{-M}=X^{-o(1)}$. Letting $\gamma\downarrow0$ and using \eqref{eq:localmain}, we obtain
\[
 \log\Pp(\A)=-M\log2+o(M)=\log\mathfrak P+o(M).
\]

\section{An explicit trial function}\label{sec:trial}
We compute a function for which both the degree and the entropy are small. The following change of variables reduces the calculation of the degree to a finite sum.

\subsection{A conformal identity}
For $g\in H^1_0(0,\pi)$ write $g_j=(2/\pi)\int_0^\pi g(t)\sin(jt)\dd t$. The Dirichlet energy of the harmonic extension
\[
 \sum_{j\ge1} g_j e^{-jv}\sin(jt),\qquad 0<t<\pi,\quad v>0,
\]
with zero data on the vertical sides, is $(\pi/2)\sum_{j\ge1}j|g_j|^2$. This follows by integrating the squares of both first derivatives. The map $z\mapsto\cos z$ maps this half-strip conformally onto the lower half-plane. Conjugating $w\mapsto2w-1$ by this map gives a conformal automorphism. Its action on the lower edge sends $0<\theta<\pi/2$ to $t=\arccos(2\cos\theta-1)$ and $\pi/2<\theta<\pi$ to a vertical side. Both vertical sides map into vertical sides.

Let $G(t)=\sum_{j=1}^m c_j\sin(jt)$ and $P_0(u)=\sum_{j=1}^m c_j U_{j-1}(u)$, with real coefficients. The transformed boundary data are $\sin\theta\,h_*(\cos\theta)$, where
\[
 h_*(x)=
 \begin{cases}
 2\sqrt{x/(1+x)}\,P_0(2x-1),& 0<x\le1,\\
 0,&-1\le x\le0.
 \end{cases}
\]
The composed harmonic extension $U$ tends to zero at infinity. Its sine coefficients at height $v$ solve $b_j''=j^2 b_j$ and are bounded, hence equal $b_j(0)e^{-jv}$. The boundary function may have a square-root singularity at $\theta=\pi/2$. For each $\eta>0$, apply Parseval's identity to the two derivatives on horizontal slices and integrate to obtain
\[
 \int_\eta^\infty\int_0^\pi|\nabla U(\theta,v)|^2\dd\theta\dd v
 =\frac{\pi}{2}\sum_{j\ge1}j|b_j(0)|^2 e^{-2j\eta}.
\]
Both sides increase to their full values as $\eta\downarrow0$. The integral is finite by conformal invariance. Since $b_j(0)=\int h_*U_{j-1}\dd\st$, we obtain
\begin{align}
 E&:=\sum_{n\ge0}(n+1)\left|\int h_*U_n\dd\st\right|^2
       =\sum_{j=1}^m j c_j^2,\notag\\
 A&:=\int h_*^2\dd\st
       =\frac8\pi\int_0^{\pi/2} x(1-x)P_0(2x-1)^2\dd\theta,\qquad x=\cos\theta .
 \label{eq:mass2}
\end{align}
In particular $\cost(h_*/\sqrt A)=E/A-1$.

To obtain admissible smooth functions, multiply $G(t)$ by smooth cutoffs with values in $[0,1]$ which vanish within distance $v$ of the endpoints and equal one at distances $\ge2v$, with derivatives $O(1/v)$. The resulting functions $G_v$ tend to $G$ in $H^1_0(0,\pi)$ since $G$ vanishes at least linearly at the ends. If $\Delta c_j$ are the sine coefficients of $G_v-G$, then
\[
 \sum_{j\ge1}j|\Delta c_j|^2\le\sum_{j\ge1}j^2|\Delta c_j|^2
     =\frac2\pi\int_0^\pi|G_v'(t)-G'(t)|^2\dd t\longrightarrow0 .
\]
The energy identity applies to the differences by the same harmonic extension argument. The pullbacks divided by $\sin\theta$ belong to $\Cinf((0,1))$ and are dominated by $|h_*|$. Hence the normalized degrees converge by the energy identity and the entropies by dominated convergence.

\subsection{The degree and the entropy}
We take $m=18$. The two rows below give $10^6 c_j$ in order, starting at $j=1$ and $j=10$, respectively.
\[
 \begin{array}{rrrrrrrrr}
 1000000&183897&-9497&2462&-985&478&-260&153&-96\\
 63&-43&31&-22&17&-13&10&-8&6 .
 \end{array}
\]
Set $P(x)=P_0(2x-1)$, $B(x)=x(1-x)P(x)^2$ and
\[
 \mathcal L(F)=\frac8\pi\int_0^{\pi/2} F(\cos\theta)\dd\theta.
\]
Then $A=\mathcal L(B)$. The moments needed below are
\begin{equation}\label{eq:moments}
 \mathcal L(x^{2i})=4\,\frac{\binom{2i}{i}}{4^i},\qquad
 \mathcal L(x^{2i+1})=\frac8\pi
 \frac{2^{2i}}{(2i+1)\binom{2i}{i}} \qquad(i\ge0).
\end{equation}
These follow by integration by parts. Substitution gives
\begin{align*}
 E&=1.067938091236,\\
 0.60687829157110&<A<0.60687829157111,\\
 2.632536135&<2/(E/A-1)<2.632536136.
\end{align*}

To bound the entropy, note that $|P(x)-1|\le\sum_{j=2}^{18}j|c_j|=0.420432<1/2$ on $[0,1]$. For $0<x\le1$ put
\[
 R(x)=-\sum_{i=1}^{128}\frac{1-2^{-i}}i(1-x)^i
       -2\sum_{i=1}^{9}\frac{(1-P(x))^i}i.
\]
The omitted terms of the expansion of $\log(2x/(1+x))$ in powers of $1-x$ are nonpositive. Since $P(x)>0$ and the tenth derivative of $\log t$ is negative for $t>0$, the ninth Taylor polynomial about $1$ bounds $\log P(x)$ from above on both sides of $1$. Thus
\[
 \log\frac{4xP(x)^2}{A(1+x)}\le\log(2/A)+R(x).
\]
Applying \eqref{eq:moments} gives
\begin{gather*}
 -0.182555355<\mathcal L(BR)/A<-0.182555354,\\
 \ent(h_*/\sqrt A)\le\log(2/A)+\mathcal L(BR)/A
    <1.010019<1.010052<\log(5000/1821).
\end{gather*}

We give the arithmetic details to make the strict inequalities reproducible. Form $P$ using $U_0=1$, $U_1(u)=2u$ and $U_{j+1}(u)=2uU_j(u)-U_{j-1}(u)$. In each application of \eqref{eq:moments} first collect the two rational coefficients of $1$ and $1/\pi$ exactly. To enclose $\pi$, use
\[
 \pi=16\arctan(1/5)-4\arctan(1/239),\qquad
 T(q)=\sum_{i=0}^{219}\frac{(-1)^i}{(2i+1)q^{2i+1}}.
\]
For $q=5,239$ the bounds are $T(q)<\arctan(1/q)<T(q)+1/(441q^{441})$. Use these rational endpoints after collecting the moments, since the coefficients of $BR$ have substantial cancellation. For $\log u$ with $u>1$ put $z=(u-1)/(u+1)$. The sum $2\sum_{i=0}^{44}z^{2i+1}/(2i+1)$ has a positive remainder at most $2z^{91}/(91(1-z^2))$.

In particular
\[
 4-2\cdot2.6325361\,(E/A-1)>5.360\cdot10^{-8}.
\]
By the convergence proved after \eqref{eq:mass2}, a smooth unit vector $h$ satisfies \eqref{eq:budget} at $c=2.6325361$ and $\ent(h)+\gamma<\log(5000/1821)$ for some $\gamma>0$. Since $1821/5000=0.3642$, $r+|\R|\le M\le J$ and $\ent(h)\ge\log2$, Proposition~\ref{prop:entropy} proves part~1 of Theorem~\ref{th:sign}. Theorem~\ref{th:main} follows by multiplicativity, with zero coefficients allowed at multiples of primes $p$ with $p^2\mid N$.

\subsection{The optimal length for a single trial function}
Define $C_*=\sup_h 2/\cost(h)$ for the smooth unit vectors in Proposition~\ref{prop:entropy}. We show
\begin{equation}\label{eq:limit}
 2.6325361<C_*<2.6325362.
\end{equation}
This concerns the choice of the single function in that proposition. It gives no upper bound on $n_f$.

Use the inner product of $L^2((0,\pi),2\dd t/\pi)$ and let $D\sin(jt)=j\sin(jt)$. The substitution in \eqref{eq:mass2} gives
\[
 A=\langle wG,G\rangle,\quad w(t)=\sqrt{\frac{1+\cos t}{3+\cos t}},\qquad
 E=\langle DG,G\rangle.
\]
Conversely, each smooth $h$ with compact support in $(0,1)$ gives a smooth $G$ with compact support in $(0,\pi)$ by the inverse change of variables. Hence $A/E$ is bounded above by the largest eigenvalue $\lambda_1$ of the compact positive operator $K=D^{-1/2}wD^{-1/2}$. Since $0\le w\le1/\sqrt2$, the min--max principle bounds its second eigenvalue by $b=1/(2\sqrt2)$.

For the above eighteen-term $G$, put
\[
 v=D^{1/2}G/\sqrt E,\qquad
 \rho=\langle Kv,v\rangle=A/E>b,\qquad H=wG-\rho DG.
\]
Writing $h_j=\langle H,\sin(jt)\rangle$ we have $(K-\rho)v=D^{-1/2}H/\sqrt E$. We keep the first eighteen terms of the squared norm and use $1/j\le1/19$ for the rest. This gives
\[
 \|(K-\rho)v\|^2=\frac1E\sum_{j\ge1}\frac{|h_j|^2}j
 \le\frac1{19E}\left(\|H\|^2+
        \sum_{j=1}^{18}(19/j-1)|h_j|^2\right)<5.96\cdot10^{-10}.
\]
Here are details of the last inequality. With $P_1(x)=\sum_{j=1}^{18}jc_j U_{j-1}(2x-1)$ the change of variables in \eqref{eq:mass2} yields
\begin{align*}
 h_j&=\mathcal L\big(x(1-x)P(x)U_{j-1}(2x-1)\big)-\rho jc_j
                 \quad(1\le j\le18),\\
 \|H\|^2&=\|wG\|^2-2\rho\mathcal L\big(x(1-x)P(x)P_1(x)\big)
                       +\rho^2\sum_{j=1}^{18}j^2c_j^2 .
\end{align*}
Divide $(1+u)(1-u^2)P_0(u)^2=(3+u)Q(u)+s$ with constant remainder $s$. Since $\int_0^\pi(3+\cos t)^{-1}\dd t=\pi/\sqrt8$, we get
\[
 \|wG\|^2=\tfrac12\mathcal L(Q_{\rm even})+s/\sqrt2,
 \qquad Q_{\rm even}(u)=\tfrac12\big(Q(u)+Q(-u)\big).
\]
An alternative computation uses the coefficients $q_j$ of $(1+u)(1-u^2)P_0(u)^2$ and the identity
\[
 \|wG\|^2=\sum_j q_jJ_j,\qquad
 J_j=\frac2\pi\int_0^\pi\frac{\cos^j t}{3+\cos t}\dd t .
\]
These moments satisfy
\[
 J_0=1/\sqrt2,\qquad J_{j+1}=V_j-3J_j,\qquad
 V_{2i}=2\binom{2i}{i}/4^i,\quad V_{2i+1}=0 .
\]
Use \eqref{eq:moments} and bound $\sqrt2$ between $m/10^{60}$ and $(m+1)/10^{60}$, where $m=\lfloor\sqrt{2\cdot10^{120}}\rfloor$. The resulting rational bounds give
\[
 \|H\|^2<1.20524\cdot10^{-8},\qquad
 \sum_{j=1}^{18}(19/j-1)|h_j|^2<2.577\cdot10^{-11}.
\]
Finally $(\lambda_1-K)(K-b)$ is nonpositive by the spectral theorem. Taking its quadratic form at $v$ gives
\[
 (\lambda_1-\rho)(\rho-b)\le\|(K-\rho)v\|^2,\qquad
 C_*\le\frac{2\lambda_1}{1-\lambda_1}<2.6325362 .
\]
The strict lower bound in \eqref{eq:limit} follows by smooth approximation of our trial function.

\section{Relative asymptotics by successive approximation}\label{sec:rel}
We approximate the indicator of a box from both sides by polynomials whose integrals differ by a small fraction of its measure. A quadratic correction in the one-variable kernel reduces the integral of the gap while preserving the order of the bounds under doubling. We then expand the product by inclusion-exclusion. The number of variables selected at each scale determines the truncation order at the next scale, and convexity bounds the total degree along each branch.

\subsection{A nested family on the interval}
\begin{lemma}\label{lem:nested}
For $K=1,2,4,\ldots$ there are real polynomials $B_K,L_K$ of degrees at most $4K$ such that, on $[-1,1]$,
\[
 L_K\le L_{2K}\le I\le B_{2K}\le B_K,\qquad
 0\le B_K-L_K\ll(1+K|x|)^{-2},
\]
where $I=\ind_{x>0}$ or $\ind_{x\ge0}$.
\end{lemma}
\begin{proof}
Use the even polynomial
\[
 F_K(x)=\left(\frac{\sin(K\arcsin x)}{Kx}\right)^2
 =\frac{1-T_K(1-2x^2)}{2K^2x^2},\qquad F_K(0)=1,
\]
where $T_K$ is the first-kind Chebyshev polynomial. Then
$0\le F_K(x)\le\min(1,(Kx)^{-2})$ on $[-1,1]$ and
$F_K(it)=(\sinh(K\operatorname{arsinh}t)/(Kt))^2\ge1$ for $t>0$. Define
\[
 S_K(x)=\frac{2x}{\pi}\int_0^\infty
 \frac{1-F_K(x)/F_K(it)}{x^2+t^2}\dd t .
\]
For $K=1$ this is zero. Otherwise it is an odd polynomial of degree at most $2K-3$. Indeed, for each $t>0$ the numerator is divisible by $x^2+t^2$ as a polynomial in $x$. Absolute integrability of the coefficients after division follows by interpolation at finitely many distinct nonzero real points in $[-1,1]$.
For $x>0$ put
\[
 C_K(x)=\frac{2x}{\pi}\int_0^\infty
             \frac{\dd t}{F_K(it)(x^2+t^2)},\qquad
 S_K(x)=1-F_K(x)C_K(x).
\]
Then $0\le C_K(x)\le1$. On doubling $K$, the factors $F_K(x)$ and $F_K(it)$
are multiplied by $\cos^2(K\arcsin x)$ and $\cosh^2(K\operatorname{arsinh}t)$,
respectively. Thus both $F_K(x)$ and $C_K(x)$ are nonincreasing under doubling.

In the two lemmas of this section let $a=0.0888$ and $b=0.8425$. Set
\begin{equation}\label{eq:new-bound}
 \begin{aligned}
 B_K&=\tfrac12+\tfrac12(1-F_K)S_K+\tfrac12F_K
            +\tfrac14(1-S_K^2)+\tfrac14(aF_K-bF_K^2),\\
 L_K(x)&=1-B_K(-x).
 \end{aligned}
\end{equation}
Both polynomials have degree at most $4K$, since $\deg F_K\le2K-2$. The negative quadratic term
reduces the integral near the jump. To control it pointwise we first prove
\begin{equation}\label{eq:kernel-lower}
 C_K(x)\ge\frac{c}{c+w},\qquad c=\frac{\pi}{3},\quad w=Kx,\quad 0<x\le1 .
\end{equation}
With $t=v/K$, the inequality $K\operatorname{arsinh}(v/K)\le v$ gives
\[
 C_K(x)\ge\frac{2w}{\pi}\int_0^\infty
       \frac{f(v)}{w^2+v^2}\dd v,\qquad
 f(v)=\left(\frac{v}{\sinh v}\right)^2 .
\]
Compare $f(v)$ with $g(v)=c^2/(c^2+v^2)$. They have equal integrals, since
\[
 \int_0^\infty f(v)\dd v
 =4\sum_{n\ge1}n\int_0^\infty v^2e^{-2nv}\dd v
 =\frac{\pi^2}{6}=\frac{\pi c}{2}=\int_0^\infty g(v)\dd v.
\]
The power series for $((\sinh v/v)^2-1)/v^2$ in $v^2$ has positive coefficients.
It increases from $1/3<1/c^2$ to infinity, so $f-g$ changes sign exactly
once, from positive to negative, say at $v_0$. Consequently
\[
 \int_0^\infty\frac{f(v)-g(v)}{w^2+v^2}\dd v
 =\int_0^\infty(f(v)-g(v))
     \left(\frac1{w^2+v^2}-\frac1{w^2+v_0^2}\right)\dd v\ge0 .
\]
Inserting $g$ in place of $f$ and integrating gives \eqref{eq:kernel-lower}.

For $x>0$ abbreviate $F=F_K(x)$, $C=C_K(x)$ and write $F',C'$ for
the values at $2K$. Expanding \eqref{eq:new-bound} gives
\[
 \begin{aligned}
 B_K(x)&=1+\tfrac14\{aF+(2C-C^2-b)F^2\},\\
 B_K(-x)&=F(1+C+a/4)-\tfrac14(2C+C^2+b)F^2.
 \end{aligned}
\]
On $[0,1]^2$ the second expression has partial derivatives with respect
to $C$ and $F$ at least $F(1-F)$ and $1/2+(a-2b)/4>0$, respectively.
It follows that $B_{2K}(-x)\le B_K(-x)$. The first expression increases
with $C$ for fixed $F$, so $C'\le C$ gives
\[
 4\big(B_K(x)-B_{2K}(x)\big)
 \ge(F-F')\{a+(F+F')(2C-C^2-b)\}.
\]
By doubling,
\[
 F+F'=\frac{1-\cos^4(K\arcsin x)}{w^2}\le w^{-2}.
\]
As $a\ge aw^2(F+F')$ and $2C-C^2=1-(1-C)^2$, \eqref{eq:kernel-lower} shows that it suffices to prove
\[
 b\le 1-\left(\frac{w}{c+w}\right)^2+aw^2 .
\]
The right side has derivative $2w(a-c/(c+w)^3)$. Its minimum for
$w>0$ occurs at $w=(c/a)^{1/3}-c$ and equals
\[
 1-\big(1-(ac^2)^{1/3}\big)^3>1-0.54^3=0.842536>b .
\]
This proves nesting. For $x\ne0$, the bound on $F_K(x)$ shows that
$B_K(x)\to I(x)$ along the powers of two. At zero,
$B_K(0)=(5+a-b)/4=1.061575$. Reflection now gives the lower bounds
for both endpoint conventions. Finally, $1-S_K^2\le2F_K$ implies
\begin{equation}\label{eq:kernel-gap}
 0\le G_K:=B_K-L_K
   =(1+a/2)F_K-\tfrac b2F_K^2+\tfrac12(1-S_K^2)
   \le(2+a/2)F_K .
\end{equation}
\end{proof}

\smallskip\noindent\emph{The range of direct product bounds.}
We first illustrate what one can obtain by multiplying one-variable bounds. Take
$k=2$, $N$ prime, and all primes $p\le y$ with
$y\to\infty$ and $y=o(\sqrt{\log N\log\log N})$.
Choose a power of two $K$ in $[c\log N/y,2c\log N/y)$ with $c=1/4$.
Apply Lemma~\ref{lem:nested}
at $(x_p-b_p)/2$, writing $L_p\le I_p\le B_p$ for the resulting
bounds on the local indicator. The elementary product inequality
underlying Selberg's box minorant (see \cite[Appendix, Theorem 25]{CEGK})
gives
\[
 \prod_p B_p-\sum_p(B_p-L_p)\prod_{q\ne p} B_q
       \le\prod_p I_p\le\prod_p B_p .
\]
Indeed, telescope the difference between the two products on the right
and use $0\le I_p\le B_p$.
The local integrals $m_p=\int I_p\dd\mup$ satisfy $m_p\gg(l_p+1)^{-3}$.
Since $l_p\le2$ for $p>y^{1/3}$,
\[
 \sum_{p\le y}\frac{\int(B_p-L_p)\dd\mup}{m_p}
 \ll\frac{\pi(y)+\pi(y^{1/3})(\log y)^3}{K}
 \ll\frac{y^2}{\log y\log N}=o(1).
\]
The product of the upper integrals is therefore
$(1+o(1))\prod_p m_p$, and the correction has integral $o(\prod_p m_p)$.
Every index $m$ in either tensor expansion is coprime to $N$ for large $N$,
and the prime number theorem gives
\[
 \log m\le4K\vartheta(y)\le(8c+o(1))\log N,\qquad
 \vartheta(y)=\sum_{p\le y}\log p .
\]
The one-variable polynomials are uniformly bounded, so their individual
$U_j$ coefficients are $O(1)$. The absolute coefficient sums are thus
$\exp(O(\pi(y)\log(2K)))=N^{o(1)}$. By \cite[Theorem 1]{SZ} with
second index one, the error at $m$ is $O_\eps(N^{-1/2}m^{1/8}(mN)^\eps)$.
The total error is $O_\eps(N^{-1/4+3\eps+o(1)})$.
Since $\prod_p m_p=N^{-o(1)}$, this proves a relative asymptotic.

Even allowing different degrees at different primes gives an obstruction
for this argument. Consider just the half intervals at $\sqrt y<p\le y$.
Let $B_p$ be any polynomial majorizing the local indicator, of degree
$d_p$, with $\sum d_p\log p\le C\log X$ for fixed $C>0$.
By continuity $B_p(0)\ge1$, even for a strict sign. Hence
$G_p(x)=B_p(x)+B_p(-x)-1\ge0$ and $G_p(0)\ge1$.
Let $q$ be the least positive odd integer with $2q-1\ge d_p$.
For $\st$ the $q$-point quadrature rule has nodes $\cos(j\pi/(q+1))$
and weights $2\sin^2(j\pi/(q+1))/(q+1)$ for $1\le j\le q$.
It is exact through degree $2q-1$, by division by $U_q$, orthogonality
and the finite sine orthogonality relations. Keeping the central node gives
\[
 2\int B_p\dd\mup-1=\int G_p\dd\mup
 \ge\frac{p}{p+1}\frac{2}{q+1}
 \ge\frac{4p}{(p+1)(d_p+6)} ,
\]
where we used $\dd\mup/\dd\st\ge p/(p+1)$ and $2(q+1)\le d_p+6$.
Over the indicated primes, Cauchy--Schwarz now gives
\[
 \prod_p\left(2\int B_p\dd\mup\right)-1
 \gg\sum_p\frac1{d_p+6}
 \ge\frac{(\sum_p\sqrt{\log p})^2}{C\log X+6\vartheta(y)}
 \gg_C\frac{y^2}{(\log y)(\log X+y)} .
\]
Thus for $y\ll\log X$ a direct product of majorants can have vanishing
relative excess only if $y^2=o(\log y\log X)$. The sums of products
constructed below avoid this restriction.

\subsection{Total degree for a product of half intervals}
Write $\nu_S=\bigotimes_{i\in S}\nu_i$. In the next lemma we take symmetric probability measures on $[-1,1]$ with Lebesgue density at most $2/\pi$. This includes $\st$ and $\mup$ for $p\ge7$. Indeed, writing $t=1/p$ and $z=\sqrt{1-x^2}$, we have
\[
 \frac{\dd\mup}{\dd x}=\frac2\pi\frac{(1+t)z}{(1-t)^2+4tz^2}
 \le\frac2{\pi(1+t)}.
\]
For $0\le t\le1/7$ the fraction increases with $z$ on $[0,1]$, since $(1-t)^2-4tz^2\ge0$. We shall use this estimate only for the primes $p>\sqrt y$.

\begin{lemma}\label{lem:box}
Let $M\ge3$ be an integer and $|S|\le M$. The product $I_S=\prod_{i\in S} I(x_i)$ admits polynomial bounds $Q_S^-\le I_S\le Q_S^+$, independent of the measures, such that for all $\nu_i$ as above
\[
 \int(Q_S^+-Q_S^-)\dd\nu_S\ll 2^{-|S|}/\log M.
\]
For all sufficiently large $M$ their total degrees are at most $49.87M\log M$.
\end{lemma}
\begin{proof}
It suffices to consider large $M$, as the constant polynomials $0$ and $1$ suffice for bounded $M$. We first estimate the one-variable integrals. The expansion
\[
 F_K(\sin\theta)=\frac1{K^2}\sum_{|j|<K}(K-|j|)e^{2ij\theta}
\]
and Parseval's identity give
\[
 \int_{-\pi/2}^{\pi/2} F_K(\sin\theta)\dd\theta=\frac\pi K,\qquad
 \int_{-\pi/2}^{\pi/2} F_K(\sin\theta)^2\dd\theta
 =\frac{\pi(2K^2+1)}{3K^3}.
\]
Write $H_K=K\int_{-1}^1G_K(x)\dd x$. To estimate differences of successive
integrals we first prove that $H_K$ has a limit.
For fixed real $z\ne0$ and $K>|z|$, the substitution $t=v/K$ gives
\[
 S_K(z/K)=\frac{2z}{\pi}\int_0^\infty
  \left(1-\frac{F_K(z/K)}{F_K(iv/K)}\right)\frac{\dd v}{z^2+v^2}.
\]
Here $F_K(z/K)\to(\sin z/z)^2$ and $F_K(iv/K)\to(\sinh v/v)^2$ for $v>0$.
The expression in parentheses lies in $[0,1]$, so $S_K(z/K)$ converges
by dominated convergence. Extend $G_K(z/K)$ by zero outside $[-K,K]$.
By \eqref{eq:kernel-gap} it is bounded by $(2+a/2)\min(1,|z|^{-2})$.
A second application of dominated convergence gives $H_K\to H_\infty$.

We claim that
\begin{equation}\label{eq:kernel-limit}
 2H_\infty/\pi<H,\qquad H=2.406 .
\end{equation}
For $z>0$ write
\[
 E(z)=1-\lim_{K\to\infty}S_K(z/K)
 =\left(\frac{\sin z}{z}\right)^2\frac{2z}{\pi}
   \int_0^\infty\left(\frac v{\sinh v}\right)^2\frac{\dd v}{z^2+v^2}.
\]
If $u_K\to z>0$, then $1-S_K(u_K/K)\to E(z)$ as well, since the integrand is dominated uniformly for $u_K$ in a compact subinterval of $(0,\infty)$.
For $K\ge2$ the trigonometric polynomial $P_K(\theta)=1-S_K(\sin\theta)^2$ has frequencies $2j$ with $|j|\le2K-3$. Averaging each frequency gives
\[
 \int_{-\pi/2}^{\pi/2}P_K(\theta)\dd\theta
 =\frac{\pi}{2K}\sum_{m=-K}^{K-1}P_K\left(\frac{m\pi}{2K}\right).
\]
The term at zero is one. At nonzero even $m$ the term vanishes since $F_K$
vanishes there. At odd $m$ it is at most $2F_K(\sin(m\pi/(2K)))\le2/m^2$
since $K|\sin(m\pi/(2K))|\ge |m|$. As $K\sin(m\pi/(2K))\to m\pi/2$
for fixed $m$, we may pass to the limit in this sum. With $z_j=(j+1/2)\pi$
this gives
\[
 \lim_{K\to\infty}\frac K\pi\int_{-\pi/2}^{\pi/2}P_K(\theta)\dd\theta
 =\frac12+\sum_{j\ge0}\big(2E(z_j)-E(z_j)^2\big).
\]
By nonnegativity of the entire gap in \eqref{eq:kernel-gap}, we can
drop the factor $\cos\theta$ after the change of variables $x=\sin\theta$.
Using the integrals of $F_K$ and $F_K^2$ above, we obtain
\begin{align*}
 \frac{2H_K}{\pi}
 &\le\frac{2K}{\pi}\int_{-\pi/2}^{\pi/2}G_K(\sin\theta)\dd\theta\\
 &=2+a-b\,\frac{2K^2+1}{3K^2}
            +\frac K\pi\int_{-\pi/2}^{\pi/2}P_K(\theta)\dd\theta .
\end{align*}
In particular,
\[
 \frac{2H_\infty}{\pi}\le\frac52+a-\frac{2b}{3}
           +\sum_{j\ge0}\big(2E(z_j)-E(z_j)^2\big).
\]
The integral of $(v/\sinh v)^2$ computed in Lemma~\ref{lem:nested}
gives $E(z_j)\le\pi/(3z_j^3)$. By convexity,
$\sum_{j\ge1}(j+1/2)^{-3}\le8/27+\int_2^\infty t^{-3}\dd t=8/27+1/8$.

For $j=0$ we use $(\sinh v/v)^2\ge(1+v^2/9)^3$, by comparison of Taylor coefficients. Put
\[
 J_m(u,z)=\frac{2z}{\pi}\int_0^\infty
      (1+v^2/u^2)^{-m}\frac{\dd v}{z^2+v^2}\qquad (u,z>0).
\]
Partial fractions give $J_1=u/(u+z)$, and differentiation gives $J_{m+1}=J_m-u\partial_u J_m/(2m)$. Thus
\[
 E(z_0)\le\frac{J_3(3,z_0)}{z_0^2}
  =\frac{3(72+27z_0+3z_0^2)}{8z_0^2(3+z_0)^3}<0.194 .
\]
Since $2u-u^2$ increases on $[0,1]$, this proves \eqref{eq:kernel-limit}.
Indeed,
\[
 \frac{2H_\infty}{\pi}
 <\frac52+0.388-0.194^2+\frac{2}{3\pi^2}\left(\frac8{27}+\frac18\right)
     +a-\frac{2b}{3}
 <2.405955<2.406 .
\]

\smallskip\noindent
\emph{Successive bounds for the product.}
Set $K_l=2^l$, $w_l=M/K_l$, $B_l^*=B_{K_l}$ and $d_l=B_{l-1}^*-B_l^*$ for $l\ge1$. By symmetry and the density bound,
\[
 2\int B_K\dd\nu_i=1+\int G_K\dd\nu_i\le1+\frac{2H_K}{\pi K}.
\]
Nesting and reflection give $G_{K/2}-G_K\ge0$ for $K\ge2$. Hence
\[
 2\int(B_{K/2}-B_K)\dd\nu_i
 =\int(G_{K/2}-G_K)\dd\nu_i\le\frac{2}{\pi K}(2H_{K/2}-H_K).
\]
Since $2H_{K/2}-H_K\to H_\infty$, we may choose an absolute $l_0\ge1$ so that both $2H_{K_l/2}/\pi$ and $2(2H_{K_l/2}-H_{K_l})/\pi$ are below $H$ for all $l\ge l_0$, by \eqref{eq:kernel-limit}. Hence
\begin{equation}\label{eq:box-masses}
 2\int d_l\dd\nu_i\le H/K_l,\qquad
 2^{|S|}\int\prod_{i\in S}B_{l-1}^*(x_i)\dd\nu_S\le e^{2Hw_l}.
\end{equation}

We construct upper and lower bounds $P^\pm_{l,S}$ for $\prod_{i\in S}B_l^*(x_i)$, starting with the exact product at $l=l_0-1$. We allow the truncation order at a given step to depend on the sizes of the subsets chosen at higher levels. This will let us control the sum of the degrees along each branch of the expansion.

At level $l$ choose an even integer $m\ge2$. Put $d_T=\prod_{i\in T}d_l(x_i)$. The Bonferroni inequalities bound $\prod_{i\in S}(B_{l-1}^*-d_l)(x_i)$ from above and below by
\[
 \sum_{\substack{T\subseteq S\\ |T|\le h}}(-1)^{|T|}d_T
       \prod_{i\in S\setminus T} B_{l-1}^*(x_i)
\]
with $h=m$ and $h=m-1$, respectively. Indeed, after division by the old product this is inclusion-exclusion for independent events of probabilities $d_l/B_{l-1}^*$. If an old factor vanishes, so does the corresponding $d_l$, and the inequalities still hold. In the upper sum replace the last product by $P^+_{l-1,S\setminus T}$ for even $|T|$ and by $P^-_{l-1,S\setminus T}$ for odd $|T|$. Reverse the choices in the lower sum. Since $d_l\ge0$, this preserves both inequalities.

We record explicitly the dependence on the truncation choices. At a node
with parameter $z$ let $m=m(l,z)$, and let $z'_j$ denote the parameter
passed to level $l-1$ for every subset of size $j$. When no choice is
needed we suppress the parameter. For each common subset $T$ both
sums must use the same pair $P^\pm_{l-1,S\setminus T}(z'_{|T|})$.
Write $\Delta_{l,S}(z)=P^+_{l,S}(z)-P^-_{l,S}(z)$. For odd $|T|$
the exchange of bounds cancels the minus sign. Thus
\begin{align*}
 \Delta_{l,S}(z)
 &=\sum_{\substack{T\subseteq S\\ |T|<m}}d_T
                    \Delta_{l-1,S\setminus T}(z'_{|T|})\\
 &\quad+\sum_{\substack{T\subseteq S\\ |T|=m}}d_T
                    P^+_{l-1,S\setminus T}(z'_m).
\end{align*}
Let $e_l(z)$ be the supremum of $2^{|S|}\int\Delta_{l,S}(z)\dd\nu_S$
over the allowed sets and measures for these choices.
By \eqref{eq:box-masses} the normalized integral of the last upper
polynomial is at most $e^{2Hw_l}+e_{l-1}(z'_m)$ whenever it occurs.
Since the factors involve disjoint variables, $\binom{|S|}j\le M^j/j!$
gives, also when $m>|S|$,
\begin{equation}\label{eq:box-recurrence}
 e_l(z)\le\sum_{j=0}^{\min(m,M)}\frac{(Hw_l)^j}{j!}e_{l-1}(z'_j)
         +e^{2Hw_l}\frac{(Hw_l)^m}{m!}.
\end{equation}

\smallskip\noindent
\emph{Choice of the truncation orders.}
Let $n$ be the largest index with $w_n\ge(\log M)^4$, and $L$ the smallest with $K_L\ge M\log M/(2\cdot10^8)$. For sufficiently large $M$ we have $l_0\le n<L$. Put $\eta=1/\log M$ and
\[
 f(0)=0,\qquad f(t)=t\log(t/(eH))\quad(t>0).
\]
For $l_0\le l\le n$ construct a pair of bounds for each $z\in[-H-\eta/2,H]$. Choose the unique $s>eH$ with $f(s)=z+2H+\eta$ and take
\[
 m=2\left\lceil sw_l/2\right\rceil,\qquad
 t_j=\min(j/w_l,s),\qquad z'_j=\frac{z-f(t_j)}2\quad(0\le j\le m).
\]
Use parameter $z'_j$ for all subsets of size $j$ at the next step down. Since $-H\le f(t_j)\le f(s)$, every $z'_j$ belongs to the same interval. At level $l_0-1$ the bounds are exact for every parameter.

Put $\mathcal F_l=\sup_z e^{zw_l}e_l(z)$. For $0\le j\le m$,
\[
 \frac{(Hw_l)^j}{j!}\le \exp(-w_l f(t_j)).
\]
Indeed $j!\ge(j/e)^j$ for $j\ge1$, and $f$ increases beyond $s$. Since $w_{l-1}=2w_l$, each term of the sum in \eqref{eq:box-recurrence}, multiplied by $e^{zw_l}$, is at most
\[
 e^{(z-f(t_j))w_l}e_{l-1}(z'_j)
 =e^{z'_j w_{l-1}}e_{l-1}(z'_j)\le\mathcal F_{l-1}.
\]
As $t_m=s$, the last term after multiplication is at most $e^{-\eta w_l}$. Thus
\[
 \mathcal F_{l_0-1}=0,\qquad
 \mathcal F_l\le (M+1)\mathcal F_{l-1}+\exp(-(\log M)^3).
\]
In particular $\mathcal F_n\le\exp(-(\log M)^3+O((\log M)^2))$.

We use the pair with $z_n=H$ at level $n$. Along any branch of its expansion let $j_l$ be the selected subset size and $z_l$ the parameter at level $l$, and write $t_l^*=\min(j_l/w_l,s)$ with $s$ chosen at that step. For the empty product we continue with $j_l=0$. The rule for the parameters gives
\[
 \sum_{l=l_0}^n f(t_l^*)=z_n-\sum_{l=l_0}^{n-1}z_l-2z_{l_0-1}
 \le Hn+o(n).
\]
Put $h=n-l_0+1$ and $\bar t=h^{-1}\sum_{l=l_0}^n t_l^*$.
As $l_0$ is fixed, $h\sim n$. Jensen's inequality and
$3.5912\log(3.5912/e)>1.0001$ give
\[
 f(\bar t)\le h^{-1}\sum_{l=l_0}^n f(t_l^*)\le H+o(1)<f(3.5912H).
\]
If $\bar t>H$, then $f'(t)=\log(t/H)>0$ on $(H,\infty)$, so
$\bar t<3.5912H$. The same bound is immediate for $\bar t\le H$.
Thus $\sum_{l=l_0}^n t_l^*\le(3.5912H+o(1))n$.
Since $j_l\le w_l t_l^*+2$, the degree of either bound at level $n$
is at most
\[
 4K_{l_0-1}M+4M(3.5912H+o(1))n+8\sum_{l=l_0}^n K_l .
\]

\smallskip\noindent
\emph{The remaining levels.}
For $n<l\le L$ use a common truncation order $m=2R_l$ at each level, where
\[
 R_l=\left\lceil20w_l+\sqrt{w_l\log M}\right\rceil .
\]
At level $n+1$ every subset passes the same parameter $H$ to level $n$.
Above this point all choices are independent of the subset.
Suppressing the parameters, \eqref{eq:box-recurrence} gives
\[
 e_l\le e^{Hw_l}e_{l-1}+e^{2Hw_l}\frac{(Hw_l)^{2R_l}}{(2R_l)!},
 \qquad e_n=e_n(H)\le e^{-Hw_n}\mathcal F_n .
\]
Using $\sum_{i=l+1}^Lw_i\le w_l$, we get
\[
 e_L\le\mathcal F_n+\sum_{l=n+1}^L e^{3Hw_l}
               \left(\frac{eHw_l}{2R_l}\right)^{2R_l}.
\]
For $u_l=20w_l/R_l$ we have $u_l\le1$ and $u_l\le20R_l/\log M$. Since $3H/20+2\log(eH/40)<-1$, each summand is at most
\[
 e^{-R_l}u_l^{2R_l}\le e^{-R_l}(20R_l/\log M)^2\ll(\log M)^{-2}.
\]
Since $L-n=O(\log\log M)$, it follows that $e_L\ll1/\log M$.

To pass to the indicator put $G=G_{K_L}$ and take
\[
 Q_S^+=P_{L,S}^+,\qquad
 Q_S^-=P_{L,S}^--\sum_{i\in S}G(x_i)P_{L,S\setminus\{i\}}^+ .
\]
Indeed $0\le B_{K_L}-I\le G$, so telescoping gives the pointwise bounds. By \eqref{eq:box-masses} at $l=L+1$ the normalized upper integrals are at most $e_L+\exp(H w_L)$. Since $\int G\dd\nu_i\le H/K_L$, the correction adds $O(M/K_L)=O(1/\log M)$ to the normalized gap.

Each level above $n$ adds at most $8R_l K_l$ to the degree and the final correction adds at most $4K_L$. We have
\[
 \sum_{l=n+1}^L R_lK_l
 \le20M(L-n)+(2+\sqrt2)\sqrt{M\log M\,K_L}+2K_L .
\]
Here $L-n=O(\log\log M)$, $n\sim\log M/\log2$, $K_n\le M/(\log M)^4$ and $K_L<M\log M/10^8$. Combining the degree bounds, we obtain for the larger degree $D_M$ of $Q_S^\pm$, uniformly in $S$,
\[
 \limsup_{M\to\infty}\frac{D_M}{M\log M}
 \le\frac{4\cdot3.5912H}{\log2}+\frac{8(2+\sqrt2)}{10^4}
       +\frac{20}{10^8}<49.86474<49.87 .
\]
\end{proof}

The same argument applies to symmetric densities bounded by $12/\pi$, with degree at most $49.87(6M)\log(6M)$. Indeed, for $|S|\le M$ the upper bounds for the one-variable excess integrals are multiplied by six. Taking $6M$ in place of $M$ throughout the choice of parameters absorbs this factor in the product bound and in the bound for $\binom{|S|}j(6H/K_l)^j\le(6HM/K_l)^j/j!$.

\subsection{Proof of Theorem~\ref{th:relative} and completion of Theorem~\ref{th:sign}}
Fix $A>0$ and assume the hypotheses of Theorem~\ref{th:relative}. Write $\U_1=\{p\in\U:p>\sqrt y\}$ and $\U_0=\U\setminus\U_1$, so that $r=|\U_1|$. Here we use the parameter
\[
 M=\max\{r,\lceil y^{2/3}\rceil\}
\]
in place of \eqref{eq:scale}. Thus $M\le J$ for large $y$ and $\log M\asymp\log y$. All primes in $\U_1$ then exceed $7$. Apply Lemma~\ref{lem:box} to $S=\U_1$ and denote the bounds by $Q^\pm$.

For the small primes choose a common power of two $K$ with
\[
 \frac{\sqrt y}{10000(1+A)}\le K<\frac{2\sqrt y}{10000(1+A)}.
\]
For each $p\in\U_0$ use Lemma~\ref{lem:nested} to define
\[
 \widetilde B_p=B_K\big((x_p-b_p)/2\big),\qquad
 \widetilde L_p=L_K\big((x_p-b_p)/2\big).
\]
For either $\nu_p=\mup$ or $\nu_p=\st$, the density is at most $12/\pi$ and
$m_p=\nu_p([b_p,1])\ge16/(9(l_p+1)^3)$ as in the proof of \eqref{eq:localmain}.
Hence $\int(\widetilde B_p-\widetilde L_p)\dd\nu_p\ll1/K$ by a change of variables. Since $l_p\le2$ for $p>y^{1/3}$, we have
\[
 \sum_{p\in\U_0}\frac{\int(\widetilde B_p-\widetilde L_p)\dd\nu_p}{m_p}
 \ll_A\frac{\pi(y^{1/3})(\log y)^3+\pi(\sqrt y)}{\sqrt y}
 \ll_A \frac1{\log y}.
\]
Let $\I_0,\I_1$ be the products of the required local indicators over $\U_0,\U_1$, respectively. Put
\[
 B=\prod_{p\in\U_0}\widetilde B_p,\qquad
 C=\sum_{p\in\U_0}(\widetilde B_p-\widetilde L_p)
       \prod_{\substack{q\in\U_0\\q\ne p}}\widetilde B_q,\qquad
 F^+=BQ^+,\quad F^-=BQ^--CQ^+ .
\]
Telescoping gives $0\le B-\I_0\le C$. Since $B,C,\I_1$ are nonnegative, we obtain
\[
 F^-\le B\I_1-C\I_1\le \I_0\I_1\le F^+ .
\]
This holds regardless of the sign of $Q^-$. Multiplication by the indicator $V$ gives $VF^-\le\ind_{\A}\le VF^+$.

Write $\nu$ for either product measure, with marginals $\mup$ or with all marginals $\st$. For $p\in\U_0$ put $u_p=m_p^{-1}\int(\widetilde B_p-\widetilde L_p)\dd\nu_p$. We have
\[
 \prod_{p\in\U_0}m_p\le\int B\dd\nu
 \le\exp\Big(\sum_{p\in\U_0}u_p\Big)\prod_{p\in\U_0}m_p,\qquad
 \int C\dd\nu\le\Big(\sum_{p\in\U_0}u_p\Big)\int B\dd\nu .
\]
Using the relative gap estimate above, independence and Lemma~\ref{lem:box}, we get
\[
 \int F^\pm\dd\nu
 =2^{-r}\Big(\prod_{p\in\U_0}m_p\Big)\big(1+O_A(1/\log y)\big).
\]
For the laws $\mup$ the main term is $2^{|\R|}\mathfrak P$. For the laws $\st$ we deduce that both $L^1$ norms are $O_A(1)$ since $F^+\ge0$ and $|F^-|\le F^++(F^+-F^-)$.

Let $D$ be the larger of the total degrees of $F^\pm$. We have
\[
 D\le49.87M\log M+4K\pi(\sqrt y).
\]
To check the first condition in \eqref{eq:support}, note that
\[
 M\log M\le r\log(2+r)+O(y^{2/3}\log y),\qquad
 y^{2/3}(\log y)^2=o(\log X).
\]
For the small primes, our choice of $K$ and the prime number theorem give
\[
 4K\pi(\sqrt y)\log y
 \le\left(\frac{0.0016 A}{1+A}+o(1)\right)\log X .
\]
Keeping the contribution of the ramified primes in \eqref{eq:relativebudget}, we obtain
\[
 \begin{aligned}
 D\log y+\log d_{\R}
 &\le49.87r\log(2+r)\log y+\log d_{\R}+(0.0016+o(1))\log X\\
 &\le(3.9916+o(1))\log X.
 \end{aligned}
\]
We may thus take $\delta=0.005$. For the coefficient bound, $D\ll y$ since $J\log J\sim y$. By $\binom{D+J}{J}\le(e(1+D/J))^J$ we obtain
\[
 \binom{D+J}{J}(1+D/J)^J\int |F^\pm|\dd\st^{\otimes|\U|}
 \ll_A\exp\big(O(J\log\log y)\big)=X^{o(1)},
\]
where $J\log\log y=o(\log X)$ even for $y\asymp\log X$.

Applying \eqref{eq:transfer} to the two bounds now gives
\[
 \Pp(\A)=\mathfrak P\big(1+O_A(1/\log y)\big)+O(X^{-\eta'}).
\]
By \eqref{eq:localmain}, $\mathfrak P\ge\exp(-O(J))=X^{-o(1)}$, so the last error is $o(\mathfrak P/\log y)$. This proves Theorem~\ref{th:relative}.

Finally, for $1\le|\Q|\le y^{2/3}$ and $y=o(\log X)$ we may take $A=1$. The relative estimate gives
\[
 \log\Pp(\A)-\log\mathfrak P=O(1/\log y)=o(|\Q|).
\]
Together with Section~\ref{sec:logdense} this proves part~3 of Theorem~\ref{th:sign}.

\subsection{Proof of Corollary~\ref{cor:powers}}\label{sec:powers}
Take $N=1$ and write $L=\log y$, $l_p=\lfloor L/\log p\rfloor$ and $J_0=\lfloor L/\log2\rfloor$. We first evaluate the local product, independently of $k$. We have
\[
 \log\mathfrak P_{\rm all}(y)=\sum_{p\le y}\log A_{l_p}
        +\sum_{p\le y}\log\frac{\mup(I_{l_p})}{A_{l_p}}.
\]
As $A_1=1/2$ and $l_p\ge j$ exactly when $p\le y^{1/j}$, telescoping gives
\[
 \sum_{p\le y}\log A_{l_p}
 =-\pi(y)\log2-\sum_{j=2}^{J_0}\kappa_j\pi(y^{1/j}).
\]

For the second sum write $Z(x)=4(1-x^2)$ and $t_p=p^{-1}(1-p^{-1})^{-2}$. The density factors as
\[
 \frac{\dd\mup}{\dd\st}(x)
 =\frac{1+1/p}{(1-1/p)^2}\frac1{1+t_p Z(x)} .
\]
The conditional mean of $Z$ on $I_j$ under $\st$ is $\beta_j$. Since $Z^2\le4Z$, the conditional mean of $(1+t_p Z)^{-1}$ is $1-\beta_j/p+O(\beta_j/p^2)$ by the identity $(1+u)^{-1}=1-u+u^2/(1+u)$. It lies in $[1/9,1]$ even for $p=2$ and differs from one by at most $t_p\beta_j$. Taking logarithms therefore gives, uniformly in $p,j$,
\[
 \log\frac{\mup(I_j)}{A_j}
 =\log\frac{1+1/p}{(1-1/p)^2}-\frac{\beta_j}p+O(\beta_j/p^2).
\]
Since $\beta_{l_p}\ll(\log p/L)^2$, the errors sum to $O(L^{-2})$. By Mertens' product theorem with the remainder obtained from the classical prime number theorem,
\[
 \sum_{p\le y}\log\frac{1+1/p}{(1-1/p)^2}
 =\sum_{p\le y}\big(\log(1-p^{-2})-3\log(1-p^{-1})\big)
 =3\log L+3\gamma_{\rm E}-\log\zeta(2)+O(L^{-2}).
\]
Indeed, partial summation in the prime number theorem gives, for $t\ge2$,
\[
 M_1(t):=\sum_{p\le t}1/p=\log\log t+B_1+O((\log t)^{-3}).
\]
The terms of order $p^{-2}$ and higher in the logarithm of the Mertens product have an absolutely convergent sum with tail $O(1/y)$, which gives the stated precision.

We retain the cancellation between adjacent intervals when summing $\beta_{l_p}/p$. For $1\le j\le J_0$ put
\[
 R_j=M_1(e^{L/j})-\log(L/j)-B_1\ll (j/L)^3.
\]
For $j<J_0$ the primes with $l_p=j$ lie in $(y^{1/(j+1)},y^{1/j}]$, so their contribution is
$\beta_j\big(\log(1+1/j)+R_j-R_{j+1}\big)$. Now
\[
 \beta_j=4\frac{\int_0^{\theta_j}\sin^4\theta\dd\theta}
                {\int_0^{\theta_j}\sin^2\theta\dd\theta}
   =\frac{12\pi^2}{5(j+1)^2}+O((j+1)^{-4}).
\]
In particular $|\beta_j-\beta_{j-1}|\ll j^{-3}$ for $j\ge2$. Summing by parts gives
\[
 \sum_{j<J_0}\beta_j(R_j-R_{j+1})
 =\beta_1R_1+\sum_{2\le j<J_0}(\beta_j-\beta_{j-1})R_j
                   -\beta_{J_0-1}R_{J_0}\ll L^{-2}.
\]
Since $2\le y^{1/J_0}<4$, the final block contributes $O(J_0^{-2})$.
The tail of $\sum_{j\ge1}\beta_j\log(1+1/j)$ starting at $J_0$ is also $O(J_0^{-2})$. This proves the expansion for $\log\mathfrak P_{\rm all}(y)$, including the constant $C_{\st}$. Finally, in the asserted range of $y$ the relative error in Theorem~\ref{th:relative} gives
$\log\Pp(n_f>y)=\log\mathfrak P_{\rm all}(y)+O(L^{-1})$.\hfill$\square$

\end{document}